\documentclass[11pt]{amsart}
\usepackage[a4paper,hmargin=30mm,vmargin=29mm,headheight=15pt]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Boundary fibres and smooth extension of proper holomorphic mappings},pdfauthor={Armen Edigarian}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\R}{\mathbb R}
\newcommand{\oo}{\mathcal O}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\mathrm d}
\newcommand{\ol}{\overline}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\bh}{\mathbf h}
\newcommand{\bg}{\mathbf g}
\newcommand{\ba}{\mathbf a}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\title[Boundary fibres of proper holomorphic mappings]{Boundary fibres and smooth extension\\
of proper holomorphic mappings}
\author{Armen Edigarian}
\address{Institute of Mathematics, Faculty of Mathematics and Computer Science,
Jagiellonian University, ul. prof. Stanis\l awa \L ojasiewicza 6,
30-348 Krak\'ow, Poland}
\email{\href{mailto:armen.edigarian@uj.edu.pl}{armen.edigarian@uj.edu.pl}}
\urladdr{\href{https://orcid.org/0000-0003-1789-1287}{https://orcid.org/0000-0003-1789-1287}}

\date{}
\begin{document}

\begin{abstract}
Let $F\colon D\to G$ be a proper holomorphic mapping of degree $m$
between bounded domains in $\C^n$ with $C^\infty$ boundaries.
We prove that $F$ extends continuously to $\ol D$ if either
$\partial D$ or $\partial G$ is of finite D'Angelo type.
In general, such an extension exists if and only if the closure
of the graph of $F$ has finite fibres over $\partial G$.
Every continuous extension is smooth, and each of these fibres
then contains at most $m$ points. No pseudoconvexity is assumed.
\end{abstract}

\maketitle

\section{Introduction}

Let $D,G\Subset\C^n$, $n\ge2$, be domains with $C^\infty$ boundaries
and let $F\colon D\to G$ be a proper holomorphic mapping of degree $m$.
Denote by $\Gamma$ the closure of the graph of $F$ in
$\ol D\times\ol G$. For $q\in\partial G$ put
\[
 L_q=\{p\in\partial D:(p,q)\in\Gamma\}.
\]
Thus $p\in L_q$ if and only if there are $x_j\in D$ such that
$x_j\to p$ and $F(x_j)\to q$. We call $L_q$ the boundary fibre
over $q$. For a biholomorphism it is the cluster set of $F^{-1}$
at $q$. For a proper mapping it is useful to consider also the
unordered $m$-tuple $X(y)$ of inverse images of $y\in G$, counted
with multiplicities. We use the distance
\[
 d_{\rm sym}([x_1,\ldots,x_m],[x'_1,\ldots,x'_m])
 =\min_{\pi\in S_m}\max_i|x_i-x'_{\pi(i)}|.
\]

\begin{thm}\label{equiv}
The following conditions are equivalent.
\begin{enumerate}
\item $F\in C^\infty(\ol D)$.
\item $\#L_q\le m$ for every $q\in\partial G$.
\item $L_q$ is finite for every $q\in\partial G$.
\item The mapping $y\mapsto X(y)$ extends continuously to $\ol G$.
\item For every $p\in\partial D$ there is $q_p\in\partial G$ such that
\[
 |F(x)-q_p|=o(|x-p|^{1/2})\qquad (D\ni x\to p).
\]
\end{enumerate}
\end{thm}

When $F$ is continuous on $\ol D$, the set $L_q$ is the ordinary
inverse image of $q$ under the extension. A priori a continuum
in $\partial D$ could be mapped to one point. Our second theorem
excludes this possibility. In particular, continuity of $F$ on
$\ol D$ can be added to the equivalent conditions above.

\begin{thm}\label{continuous}
If $F$ extends continuously to $\ol D$, then $F\in C^\infty(\ol D)$.
Moreover, the coefficients in $(\xi,T)$ of
\[
 \prod_{x\in X(y)}(T-\xi\cdot x),\qquad
 \xi\cdot x=\sum_{j=1}^n\xi_jx_j ,
\]
are smooth on $\ol G$. The extended inverse images satisfy
\[
 d_{\rm sym}(X(y),X(y'))\le C|y-y'|^{1/m}
 \qquad(y,y'\in\ol G).
\]
\end{thm}

Here and below smoothness on a closure means that all derivatives
extend continuously from the interior. Theorem~\ref{continuous}
extends Li's Theorem~1.1 \cite{Li} to domains which need not be
pseudoconvex. For pseudoconvex domains Li also proves that
continuity of $|F|^2$ suffices \cite[Theorem 2.1]{Li}. For $m=1$
the symmetric coefficients give the components of $F^{-1}$.
We then recover Sarkar's theorem \cite[Theorem 1.1]{S} on
smooth extension of a biholomorphism and its inverse under the
sole assumption of boundary continuity in one direction.
For $m>1$ the exponent $1/m$ in Theorem~\ref{continuous} is best
possible even when $G$ is the unit ball (see Section~\ref{examples}).

The role of the fibres is already apparent in Li's proof. Once
the inverse fibres of the closed graph are finite, polynomial
interpolation on each fibre and a partition of unity in the
target give the approximation used in \cite[Proposition 2.2
and p.~16]{Li}. Here we use holomorphic traces and estimates
for derivatives in place of weighted Bergman projections.

We use D'Angelo $1$-type throughout. For a smooth defining function
$r$ at $p$ this is the supremum of
$\operatorname{ord}_0(r\circ\gamma)/\operatorname{ord}_0(\gamma-p)$
over all nonconstant holomorphic curve germs
$\gamma\colon(\C,0)\to(\C^n,p)$, including singular ones.

\begin{thm}\label{finite}
If either $\partial D$ or $\partial G$ is of finite type, then
$F$ extends continuously to $\ol D$ and hence smoothly.
\end{thm}

The two assertions have different proofs. When $\partial D$ is
of finite type, every point of $L_q$ is isolated. Compactness
then gives finiteness of the fibre. When $\partial G$ is of finite
type, an estimate for analytic discs gives continuity of $F$
directly, and Theorem~\ref{continuous} gives smoothness.

For pseudoconvex domains the smooth extension theorem of Bell and Catlin \cite{BC} and
Diederich and Forn\ae ss \cite{DF}, together with Catlin's
subellipticity theorem \cite{Ca}, gives smooth extension when
$\partial D$ is of finite type. See also
\cite[Theorem 1.4]{F}. In the same pseudoconvex setting, the
author's results \cite[Theorems 1.1 and 1.2]{EP} on H\"older
continuity, combined with Li's theorem, give smooth extension
in dimension two and, in arbitrary dimension, whenever either
boundary contains no nonconstant analytic disc. For real-analytic
boundaries the inverse correspondence plays an important part
in the work of Diederich and Pinchuk \cite{DP} in dimension two.
We refer to \cite{E} for the real-analytic case in higher dimensions.

A more general sufficient condition for smooth extension involves
the directions of the normals along $L_q$. We use the terminology
of Sarkar \cite[Definition 1.5]{S}. Write $\nu_p$ for the inward
unit normal at $p\in\partial D$ and take the Hermitian product
to be linear in its first argument. A compact set $K\subset\partial D$
\emph{admits almost normal holomorphic fields} if there are
$c_*,C_*>0$ such that for every $\epsilon>0$ there is a holomorphic
vector field $V$ in a neighbourhood of $K$ with
\begin{equation}\label{normal}
 |V(p)|\le C_*,\qquad \re\ip{V(p)}{\nu_p}\ge c_*,
 \qquad |\im\ip{V(p)}{\nu_p}|\le\epsilon\quad (p\in K).
\end{equation}
The neighbourhood may depend on $\epsilon$.

\begin{thm}\label{main}
If every $L_q$, $q\in\partial G$, admits almost normal holomorphic
fields, then $F\in C^\infty(\ol D)$.
\end{thm}

This extends the smoothness assertion of Sarkar's criterion \cite[Theorem 1.6]{S} to
proper mappings of arbitrary degree. A finite set admits the
constant normal fields on disjoint neighbourhoods of its points.
Thus Theorem~\ref{main} gives \textup{(3)}$\Rightarrow$\textup{(1)}
in Theorem~\ref{equiv}.

For the sign of the Levi form we use a defining function
\emph{negative} in the domain. Let $E^+(D)$ be the set of points of
infinite type of $\partial D$ at which the Levi form is positive
semidefinite on the complex tangent space.

\begin{thm}\label{fibres}
Each $L_q$ has at most $m$ connected components. Every point of
finite type in $L_q$ is isolated in $L_q$. If the Levi form has a
negative eigenvalue at $q$ or at some $p\in L_q$, then $\#L_q\le m$.
In particular, each nonsingleton component of $L_q$ is contained
in $E^+(D)$.
\end{thm}

\begin{cor}\label{geom}
Suppose that every connected component of $E^+(D)$ has
two-dimensional Hausdorff measure zero. Then $F\in C^\infty(\ol D)$.
\end{cor}

For $m=1$ the assertions concerning the source in Theorem~\ref{fibres}
and Corollary~\ref{geom} are due to Sarkar
\cite[Theorem 1.8 and Corollary 1.9]{S}. In that case the roles of
the domains may be interchanged. For $m>1$ a finite-type point
of $\partial D$ gives isolation of one point of $L_q$. In
dimension two a single point of finite type on the target side
gives a bound for the whole fibre.

\begin{thm}\label{dimtwo}
Let $n=2$. If $q\in\partial G$ is of finite type, then $\#L_q\le m$.
The same conclusion holds at a point of infinite type if for
each $p\in L_q$ there are $C_p,\alpha_p>0$ such that
\begin{equation}\label{pointwise}
 |F(x)-q|\le C_p|x-p|^{\alpha_p}\qquad (x\in D\text{ near }p).
\end{equation}
In particular, if $\partial G$ is of finite type, $F$ extends
continuously to $\ol D$ without any type assumption on $\partial D$.
\end{thm}

The last assertion is a special case of Theorem~\ref{finite}.
The bound on $\#L_q$, however, requires no type assumption on
$\partial G$ away from $q$. In arbitrary
dimension we obtain the same bound at points of $\partial G$
whose weighted homogeneous model is of finite type everywhere
(Proposition~\ref{modelprop}).

\subsection*{Outline of the proofs}
We use the two transformations of holomorphic volume forms associated with $F$.
Write $J=\det F'$ and, at regular values, put
\[
 T_+P(x)=J(x)P(F(x)),\qquad
 T_-P(y)=\sum_{F(x)=y}\frac{P(x)}{J(x)} .
\]
The two operators are adjoint for the unweighted volume integrals.
Already for $(z,w)\mapsto(z^2,w)$, inserting a smooth factor
equal to $\bar z$ near the origin in $T_-1$ gives $\bar z/z$
at $(z^2,w)$ for $z\ne0$. Thus one must take care in localising
the sum over the inverse images. Sections~\ref{distances} and
\ref{pair} contain the estimates common to the two transformations.
We use analytic discs as in \cite{E} to compare the boundary
distances and follow Sarkar \cite{S} in estimating a translated
integral. In Sections~\ref{loc} and \ref{upper} we apply this
estimate to $T_+$ under the hypothesis on the normal fields.

The proof of Theorem~\ref{continuous} uses both transformations.
Let $S_F$ be the closed subset of $\partial D$ where $F$ fails
to be locally smooth up to the boundary. We define a second closed
set $S_T\subset\partial D$ using the local traces of the inverse
images. Suppose their union is nonempty and choose a real linear
function having a unique maximum there. We first exclude a maximum
in $S_T$ by estimating the traces. The main point in this step
is an estimate at a nonisolated point of a boundary fibre
(Lemma~\ref{loss}). At a maximum in $S_F\setminus S_T$ the local
symmetric coefficients are smooth. We use induction on the
number of inverse images that coincide there. A logarithmic
perturbation reduces the problem to a smaller number unless all
the inverse images in question coincide at every nearby singular
point. In the latter case their mean gives a holomorphic function
of $y$ and we apply the estimate for $T_+$.

In Section~\ref{geometry} we study the components of $L_q$ and
prove Theorem~\ref{finite}. For the local results on the target
side we fix $q$ and suppose that $L_q$ has more
than $m$ points. We choose $m+1$ of them by projecting $L_q$ onto
a complex line. After a suitable dilation at $q$, the inverse
images have a limit which is a holomorphic family of unordered
$m$-tuples in $L_q$. The point of the argument is to obtain a
\emph{single} such family in which all $m+1$ projected values
occur. Rouch\'e's theorem then shows that each of these values
must occur in every member of the family. The construction of
the dilations occupies Sections~\ref{dilation}--\ref{flat}.

\section{The inverse images and the boundary distances}\label{distances}

We write $d(x)=\dist(x,\partial D)$ and $s(y)=\dist(y,\partial G)$.
Near the respective boundaries we use the same letters for signed
distance, positive inside. The letter $C$ will stand for a positive
constant, not necessarily the same at each occurrence.

\subsection*{Unordered inverse images}
The fibres of $F$ are finite, being compact analytic subsets of $D$.
The mapping is onto. We write
\[
 X(y)=[x_1(y),\ldots,x_m(y)]
\]
for the unordered inverse images, repeated according to multiplicity.
We recall two elementary facts about these tuples
(cf.~\cite[pp.~297--298]{F}). For a tuple $X$ of length $j$ let
$\Pi_j(X)$ denote the coefficients in $(\xi,T)$ of
\[
 \prod_{x\in X}(T-\xi\cdot x),\qquad \xi\cdot x=\sum_{\ell=1}^n\xi_\ell x_\ell.
\]
Unique factorization shows that $\Pi_j(X)$ determines $X$.
The coefficients of $\Pi_m(X(y))$ are holomorphic in $y$, by
removability across the critical values. The same holds for any
group of entries separated from the others by the boundary of
a fixed open set. More generally, the sum of a holomorphic
function over the entries of such a group is holomorphic, also
in any additional holomorphic parameters.

For tuples $X,X'$ of length $j\le m$ in a fixed bounded set,
\begin{equation}\label{match}
 d_{\rm sym}(X,X'):=\min_{\pi\in S_j}\max_i|x_i-x'_{\pi(i)}|
 \le C|\Pi_j(X)-\Pi_j(X')|^{1/j}.
\end{equation}
Choose a linear form $\ell$ of norm one for which
$|\ell(x_i-x'_l)|\ge c|x_i-x'_l|$ for all $i,l$. The constant
$c>0$ may be chosen independently of the tuples, by compactness
of the lists of $j^2$ unit vectors and avoidance of finitely many
hyperplanes. For the scalar polynomials with roots $\ell(x_i)$
and $\ell(x'_i)$ join their coefficient vectors by a line segment.
All roots stay bounded. Substitution of any intermediate root
in the first polynomial shows that it lies within the right hand
side of \eqref{match} of some $\ell(x_i)$. In each component of
the union of slightly enlarged discs the number of roots stays
constant. Matching them in these components proves \eqref{match},
after an enlargement of $C$. In particular, Cauchy's inequalities give
\begin{equation}\label{move}
 d_{\rm sym}(X(y),X(y'))\le C\big(|y-y'|/s(y)\big)^{1/m}
 \quad\text{if }|y-y'|<s(y)/2 .
\end{equation}

\begin{prop}\label{powers}
There exist $A\ge1$, $0<b\le1$ and $c,C>0$ such that
\begin{equation}\label{power}
 c\,d(x)^A\le s(F(x))\le C\,d(x)^b,\qquad x\in D.
\end{equation}
\end{prop}

We use the displacement of analytic discs in \cite[Sections 2--3]{E}
and Sarkar's observation \cite[Section 3]{S} that one should
iterate an estimate for a radius of holomorphic extension.
We shall use the same radius for all holomorphic functions.
This makes it possible to treat the two inequalities together.

For $\Omega=D$ or $G$ fix a small $r_0>0$ and let $R_\Omega(a)$
be the supremum of the radii $r\le r_0$ for which the germ at $a$
of every $g\in\oo(\Omega)$ extends to $B(a,r)$. Write $g_a$ for
its extension to $B(a,R_\Omega(a))$. Its values belong to
$g(\Omega)$, as is seen by extending $1/(g-\lambda)$ for
$\lambda\notin g(\Omega)$. For $a'$ sufficiently close to $a$ the
segment $[a,a']$ lies in $\Omega\cap B(a,R_\Omega(a))$. Thus
$g_a$ represents the germ of $g$ at $a'$ and
$R_\Omega(a')\ge R_\Omega(a)-|a'-a|$. Interchanging the centres
shows that $R_\Omega$ is locally $1$-Lipschitz. Since the two balls
have connected intersection, $g_a$ and $g_{a'}$ agree there.
In particular $g_a(a+u)$ depends continuously on $(a,u)$ for
$|u|<R_\Omega(a)$.

\begin{lem}\label{displacement}
Put $I=\{\zeta\in\partial\D:\re\zeta\ge1/2\}$. Let $E_\zeta$
be a single holomorphic disc in $\Omega$, or a nonempty separated
group of inverse images over a holomorphic disc in $G$ when
$\Omega=D$. Assume that the family is defined near $\ol\D$ and
that all its entries are in a sufficiently small ball about
$p\in\partial\Omega$. Then for every $a\in E_0$,
\begin{equation}\label{radius}
 R_\Omega(a)\ge c_0\mu,\qquad
 \mu=\min_{\zeta\in I,\ w\in E_\zeta}R_\Omega(w),
\end{equation}
where $c_0$ and the radius of the ball may be taken independent of $p$.
\end{lem}

\begin{proof}
With $\nu_p$ the inward unit normal, put
\[
 H(\zeta)=\frac{\zeta}{8-6\zeta},\qquad v(\zeta)=\mu H(\zeta)\nu_p .
\]
Then $H(0)=0$, $|H|\le1/2$ on $\ol\D$ and
$\re H\le-1/26$ on $\partial\D\setminus I$.
Choose the ball and $r_0$ so small that throughout the enlarged
ball the gradient of signed distance differs from $\nu_p$ by at
most $1/26$. On the latter arc the distance of
$w-\lambda v(\zeta)$ to the boundary is at least
$\delta_\Omega(w)+\lambda\mu/52$ for $0\le\lambda\le1$,
where $\delta_\Omega$ denotes distance in $\Omega$.

Choose a polynomial $P$ which vanishes at the points of $E_0$
different from $a$ and takes at $a$ the reciprocal of its
multiplicity. For $g\in\oo(\Omega)$ consider
\[
 \frac1{2\pi i}\int_{\partial\D}
 \sum_{w\in E_\zeta}P(w)\,g_w(w-\lambda v(\zeta)+u)
 \frac{\dd\zeta}{\zeta},
\]
using $g$ itself off $I$. For small $u$ this is holomorphic in
$\lambda$ in a neighbourhood of $[0,1]$. For $u,\lambda$ close to
zero all arguments of $g$ lie in $\Omega$, since the entries
over $\ol\D$ form a compact subset of $\Omega$. The sum is then
holomorphic in $\zeta$ near $\ol\D$, and Cauchy's formula gives
$g(a+u)$. For each such $u$ the identity persists at $\lambda=1$
by analytic continuation in $\lambda$. At $\lambda=1$ the integral
is holomorphic for $|u|<\mu/104$, by the distance estimate off $I$
and the bound $|v|\le\mu/2$ on $I$. Thus $c_0=1/104$ will do.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{powers}]
Fix $y=F(x)$ and abbreviate $s=s(y)$, $d=d(x)$. For $s$ small
consider $y+hs\zeta\nu'$, where $\nu'$ is the inward normal at
the closest boundary point. For small fixed $h>0$ the distance
to $\partial G$ on $I$ is at least $(1+h/4)s$.
Choose $r>0$ small and a radius in $[r,2r]$ at distance at least
$r/(3m+3)$ from each $|x_i(y)-x|$. By \eqref{move}, if $h$ is
small enough, the sphere of this radius about $x$ separates a
group of inverse images throughout a neighbourhood of the closed
disc. For $s$ sufficiently small, $x$ is close to $\partial D$,
since every compact subset of $D$ has compact image in $G$. Applying
Lemma~\ref{displacement} to the group inside the sphere, we find
$x_1$ such that
\[
 s(F(x_1))\ge (1+h/4)s,\qquad R_D(x)\ge c_0R_D(x_1).
\]
Stop when the first distance exceeds a fixed small constant.
The last point belongs to a compact subset of $D$, and the
number of steps is at most $C+\log(1/s)/\log(1+h/4)$. Hence
$R_D(x)\ge c s^a$ for some $a>0$.

For the other direction take the single disc $F(x+hd\zeta\nu)$
in $G$, with $\nu$ the corresponding normal in the source.
By properness $y$ is close to $\partial G$ for $d$ small, and
Cauchy's inequalities place the disc within $Ch$ of $y$.
On $I$ the distance in the source increases by a factor of at
least $1+h/4$. We now stop when this distance exceeds a fixed
small constant. The last image lies in a compact subset of $G$,
so the same iteration gives $R_G(y)\ge c d^{a'}$ for some $a'>0$.

It remains to pass from radii to distances. If $d<R_D(x)/4$,
extend the coordinates of $F$ to the ball of radius $R_D(x)$
and apply Cauchy's inequalities on the segment from $x$ to a
nearest boundary point. By properness the endpoint maps to
$\partial G$. Thus $sR_D(x)\le Cd$, which is immediate also
when $d\ge R_D(x)/4$. Similarly, if $s<R_G(y)/4$, extend
$\Pi_m(X)$ to the corresponding ball about $y$. Its components
remain bounded. For $y'$ on the segment from $y$ to a nearest
boundary point, excluding the endpoint, \eqref{match} gives
\[
 \dist(x,X(y'))\le C(s/R_G(y))^{1/m}.
\]
All inverse images tend to $\partial D$ as $y'$ tends to the
endpoint. Hence $d^mR_G(y)\le Cs$, also when $s\ge R_G(y)/4$.
Together these estimates give \eqref{power} with
$b=1/(1+a)$ and $A=m+a'$.
\end{proof}

\subsection*{Continuity of the inverse correspondence}
Condition \textup{(3)} in Theorem~\ref{equiv} is equivalent to
continuous extension of $X$ to $\ol G$ in the metric
$d_{\rm sym}$. Indeed, let $L_q$ be finite and take disjoint
balls of radius less than $\epsilon$ about its points. In a
sufficiently small connected one-sided neighbourhood of $q$
all entries of $X(y)$ lie in the union of the balls and their
number in each ball is constant. Thus the oscillation of $X$
there is at most $2\epsilon$. Since the symmetric product of
$\ol D$ is compact, $X$ has a limit at $q$. Its distinct entries
are precisely the points of $L_q$, which also proves the converse.
If the limits exist at every boundary point, the same oscillation
estimate, by passage to the limit, gives continuity on $\ol G$.

\subsection*{Local traces and division}
For any locally separated group $Y$ put
\[
 T_Y(P)(y)=\sum_{x\in Y(y)}P(x)/J(x)
\]
at regular values. For holomorphic $P$ this is holomorphic across
the critical values whenever it is locally square integrable.
Indeed, for any measurable $B$ in the region of separation,
\begin{equation}\label{area}
 \int_B|T_Y(P)|^2\le m\int_{\{x\in Y(y),\,y\in B\}}|P(x)|^2\,\dd V(x)
\end{equation}
by the area formula, and one applies $L^2$ removability. The
right side is an integral in $x$ over the indicated preimages.
We write $T_X=T_-$ for the full group.

We recall a local form of the division argument of Bell and
Catlin \cite{BC} and Diederich and Forn\ae ss \cite[Theorem 3]{DF}.
We give the argument, following Li \cite[Lemma 2.4]{Li}, to
specify how many powers suffice.

Suppose that $H$ and $f$ are holomorphic on the inner side of
a smooth boundary near $q$. If $H$ has finite order $r$ at $q$
and $Hf^i$ is smooth up to the boundary near $q$ for
$0\le i\le r+1$, then $f$ is smooth up to the boundary near $q$.

Indeed, let $[w^j]$ denote the coefficient of $w^j$ at zero.
Since some derivative of $H$ of order $r$ is nonzero at $q$,
there are an open set of unit vectors $v$ and a smaller
neighbourhood of $q$ such that
\[
 |[w^r]h|\ge c>0,\qquad h(w)=H(z+wv),
\]
for all interior points $z$ in this neighbourhood and all such $v$.
Put $a_j=[w^j]f(z+wv)$. We prove by induction on $k\ge0$ that
$a_k$ is bounded independently of $z$ and $v$. Write
$g(w)=f(z+wv)-\sum_{j<k}a_jw^j$. The coefficient of degree
$k(r+1)+r$ in $h(w)(g(w)-a_kw^k)^{r+1}$ vanishes. Hence
\[
 0=\sum_{i=0}^{r+1}\binom{r+1}{i}(-a_k)^{r+1-i}
       [w^{ki+r}](h g^i).
\]
In this polynomial equation for $a_k$ the leading coefficient
has modulus at least $c$. The other coefficients are bounded
by the induction hypothesis and the smoothness of $Hf^i$.
The usual bound for the roots proves the assertion, including
the initial case $k=0$. The supremum over our set of directions is a norm on
the space of homogeneous polynomials of degree $k$. Equivalence
of norms now bounds every derivative of $f$ of order $k$. The bounds of order $k+1$ give continuity up to the
boundary of the derivatives of order $k$ in a smaller chart.

We shall use the following consequence at several points.
If all the functions $J(P\circ F)$, $P$ polynomial, are smooth
on a common relative neighbourhood of $p\in\partial D$, then
$F$ is smooth near $p$. Indeed, as in \cite[(2.15)]{Li},
for $x$ near $p$, $y=F(x)$, \eqref{move} gives
\[
 B(y,c s(y)d(x)^m)\subset F(B(x,d(x)/2)).
\]
Comparing volumes by the area formula and using \eqref{power}
yields
\[
 \sup_{B(x,d(x)/2)}|J|\ge c'\,d(x)^{n(A+m-1)} .
\]
Take $x$ on the inward normal at $p$. Flatness would contradict
this bound. Apply the division theorem with $H=J$ and $f=F_j$
for each component of $F$.

\section{An estimate for translated holomorphic functions}\label{pair}

For a nonnegative function $M$ put
\[
 e(M)=\limsup_{t\downarrow0}\frac{\log(1+M(t))}{\log(1/t)}.
\]
We use the square root of the sum of squared $L^2$ norms for the Sobolev norm $\|\cdot\|_{k}$,
with derivatives of orders $0$ through $k$. For holomorphic functions
we take just the complex derivatives.

Let $\Omega$ be a bounded smooth domain. Denote by $\delta$ its
distance to the boundary inside $\Omega$ and use the smooth signed
distance near the boundary, positive inside.
Put $\Omega_r=\{z\in\Omega:\delta(z)>r\}$.

We shall use the following elementary observation. Suppose a
holomorphic function $f$ in a boundary chart of $\Omega$ fails
to belong to $W^{l,2}$ in every neighbourhood of $a\in\partial\Omega$.
Then for each smaller neighbourhood $U$ of $a$ and $k>l$,
\begin{equation}\label{orderloss}
 e(r\mapsto\norm{f}_{k,U\cap\Omega_r})\ge k-l .
\end{equation}
Otherwise the norm is $O(r^{-k+l+\epsilon})$ for some $\epsilon>0$.
Translate along a fixed inward normal $v$ by $u$, $0<u\le u_0$,
in a smaller chart. Apply Taylor's formula from $u_0$ to zero
to each derivative of order $l$ evaluated at $z+uv$. The
$L^2$ norm of the integral remainder is at most
\[
 C\int_0^{u_0}u^{k-l-1}u^{-k+l+\epsilon}\,\dd u<\infty .
\]
The lower derivatives are treated in the same way. This proves
\eqref{orderloss}.

We recall two elementary facts. First, if $u$ is upper
semicontinuous on a compact set $K$, bounded above and finite
somewhere, then an arbitrarily small real linear perturbation
makes its maximum unique. In fact, for a continuous map $b$ into
a real Euclidean space consider
\[
 \Phi(\alpha)=\max_{x\in K}\big(u(x)+\alpha\cdot b(x)\big).
\]
This is a finite convex Lipschitz function. At a point of
differentiability all maximisers have the same $b(x)$, namely
$\nabla\Phi(\alpha)$. Take $b(x)=x$ for the first assertion.
We shall also use $b(x)=F(x)$. Every real linear form on $\C^n$
is the real part of a complex linear form.

Secondly, let $f$ be holomorphic in a boundary chart of a smooth
domain $\Omega$, locally $L^2$ up to the boundary, and let $\varphi$
be smooth up to the boundary with support in a fixed smaller chart.
For each integer $N\ge0$,
\begin{equation}\label{test}
 \left|\int_\Omega f\varphi\right|
 \le C_N\norm{\delta^N f}_{L^2}\norm{\varphi}_{C^N}.
\end{equation}
The norm on the right may be taken over the part of the chart
containing the support. Near the boundary choose smooth $b_j$
with $\sum b_j\partial_{\bar z_j}\delta=1$. In the integral
one can replace $\delta^i\psi$ by
\[
 \delta^i\psi-\frac1{i+1}\sum_j
 \partial_{\bar z_j}(\delta^{i+1}b_j\psi)
 =-\frac{\delta^{i+1}}{i+1}\sum_j\partial_{\bar z_j}(b_j\psi).
\]
Indeed, insert a cutoff which goes from zero to one on
$\epsilon<\delta<2\epsilon$ and has first derivatives of order
$O(\epsilon^{-1})$. The integral containing a derivative of this
cutoff is $O(\epsilon^{i+1/2}\norm{f}_{L^2})$ by Cauchy--Schwarz,
and hence tends to zero. Iteration and
a partition of unity prove \eqref{test}, also on an arbitrary
relatively open set containing the support.

\subsection*{Translation along a holomorphic field}
The following version of Sarkar's argument \cite[Sections 4--6]{S}
will be used three times. In the first application we translate
along a holomorphic field near an entire boundary fibre. In the
other two the largest order is attained at a single point and
we translate in the constant normal direction at that point.

Let $U$ be a bounded open set, $K\subset U\cap\partial\Omega$
a nonempty compact set and $g_t$ holomorphic vectors on the
intersection of $\Omega$ with a fixed neighbourhood of $\ol U$,
depending continuously on $0<t<1$ in the topology of local
uniform convergence. Write
\[
 M_c(t)=\norm{g_t}_{k,U\cap\Omega_{ct}},\qquad k\ge1 .
\]

\begin{lem}\label{positive}
Suppose for all $c>0$ the order of $M_c$ is $Q$, and that it is
strictly smaller than $Q$ after deleting any neighbourhood of
$K$. Suppose also that
\begin{align}
 \norm{g_t}_{0,U\cap\Omega}&\le C t^{-C_0},\qquad 0\le C_0<Q,
 \label{l2}\\
 |j^k g_t(z)|&\le C(t/u)^B |j^k g_u(z)|\qquad(0<u\le t<1),
 \label{compare}
\end{align}
where $j^k$ denotes the list of derivatives through order $k$
and $B>0$. Fix $c_*,C_*>0$. There is $\epsilon_0>0$ with
the following property. Let $V=\sum V_j\partial_{z_j}$ be a
holomorphic field on an open neighbourhood $U_0\subset U$ of
$K$ where $\delta$ is smooth. Suppose that
\[
 |V|\le C_*,\quad \re V\delta\ge c_* \quad\text{on } U_0,
 \qquad
 \left|\frac{V\delta}{\ol{V\delta}}-1\right|<\epsilon_0
 \quad\text{on } K .
\]
Let
$0\le\eta\le1$ be smooth of compact support in $U_0$ and equal
to one near $K$. With $\Phi$ the local holomorphic flow of $V$ put
\[
 f_{[u]}=f\circ\Phi_u,\qquad A_t=(V^{2k}g_t)_{[2t]} .
\]
For every sufficiently small $\sigma>0$ there are arbitrarily
small $t$ for which
\begin{equation}\label{lower}
 \re\int_\Omega\eta\,\ip{A_t}{g_t}\,\dd V_{\rm eucl}
 \ge c' t^{-2Q+2\sigma}.
\end{equation}
On any fixed smaller chart $U'\Subset U_0$, for all small $t$,
\begin{equation}\label{crude}
 \norm{A_t}_{0,U'\cap\Omega}\le C_\sigma t^{-k-Q-\sigma},
 \qquad |A_t(z)|\le C t^{-C_0}\delta(z)^{-2k-n}.
\end{equation}
\end{lem}

\begin{proof}
A constant will be called uniform if it is independent of
$U_0,\eta$ and of the choice of $V$ subject to the first two
bounds. The upper bound on the times under consideration may
depend on these choices. On each $U'\Subset U_0$, for
$z\in\ol\Omega\cap U'$, $r>0$ small and $|\zeta-r|\le c_1r$,
\begin{equation}\label{flow}
 \delta(\Phi_\zeta(z))\ge\delta(z)+c_2r,\quad
 |\Phi_\zeta(z)-z|\le 2C_*r,\quad
 \tfrac12\le|\det_{\R}\Phi_\zeta'(z)|\le2
\end{equation}
with uniform $c_1,c_2>0$. For the first inequality integrate
$2\re(\zeta V\delta)$ along $\Phi_{\lambda\zeta}$, $0\le\lambda\le1$.
The last follows from $\Phi_\zeta'\to I$. By Cauchy's inequalities
in complex time applied to $V^k g_t$, the norm of $A_t$ in
\eqref{crude} is bounded by $Ct^{-k}M_{c_2}(t)$. This gives the
first estimate there, and the second follows by interior estimates
in balls and \eqref{l2}.

We first choose the times at which to estimate the integral.
The order $Q$ is finite. Indeed, near $K$ the interior estimates
and \eqref{l2} give a bound $O(t^{-k-C_0})$ for the norm on
$\Omega_{ct}$, and outside a smaller neighbourhood the order
is strictly less than $Q$. Choose $B_0>2C_*+2$ and $b>Q+1$.
Put $M=M_{B_0}$ and $b'=b+B$. For $0<\sigma<Q-C_0$ there
are arbitrarily small $t$ with
\begin{equation}\label{times}
 M(t)\ge t^{-Q+\sigma},\qquad
 M(u)\le(t/u)^b M(t)\quad(0<u\le t).
\end{equation}
To see this, choose $t_0$ arbitrarily small with
$M(t_0)\ge t_0^{-Q+\sigma}$. The function $u^bM(u)$ is continuous
for small $u>0$ and tends to zero with $u$. Indeed, for positive
$u$ we have local uniform convergence of the derivatives as the
parameter tends to $u$, and the level set $\{\delta=B_0u\}$ has
measure zero. At a maximum $t$ of this function on $(0,t_0]$,
\[
 M(t)\ge(t_0/t)^b M(t_0)\ge t^{-Q+\sigma},
\]
and the second inequality in \eqref{times} follows at once.

In what follows $t$ runs through these times. For any fixed
$c>0$ and $0<u\le t$ we have
\[
 \norm{g_t}_{k,U\cap\Omega_{cu}}\le C_c(t/u)^{b'}M(t).
\]
Indeed, use \eqref{compare} with $\lambda u$ in place of $u$,
where $0<\lambda<1$ and $B_0\lambda<c$, and then \eqref{times}.
On a smaller open set $U'\Subset U_0$ interpolation gives
\[
 \frac{\norm{g_t}_{k-1,U'\cap\Omega_{cu}}}{(t/u)^{b'}M(t)}
 \le C_{U',c}
 \left(\frac{t^{-C_0}}{M(t)}\right)^{1/k}(u/t)^{b'/k}
 \le C_{U',c}\,t^{(Q-C_0-\sigma)/k}.
\]
Here we multiply $g_t$ by a fixed cutoff supported in $U_0$ and
equal to one on $U'$, and interpolate between \eqref{l2} and the
preceding bound on $\Omega_{cu}$. The interpolation constants
are bounded independently of $u$, since these domains are smooth
deformations of $\Omega$. The last bound tends to zero uniformly
for $0<u\le t$, even though its constant may depend on the cutoff.

Choose $U'$ containing $\supp\eta$, so that for small $t$ the
flow images of this support under consideration lie in $U'$.
Changing variables by \eqref{flow} gives on $\Omega\cap\supp\eta$
\begin{align}
 \norm{(V^l g_t)_{[u]}}_{L^2}
 &\le C(t/u)^{b'}M(t) \quad (0\le l\le k),\label{right}\\
 \norm{(V^{k+i}g_t)_{[2t-u]}}_{L^2}
 &\le C_i t^{-i}M(t)\quad(i\ge0).\label{left}
\end{align}
For $l<k$ the constant in \eqref{right} can be replaced by $o(1)$.
For $l=k$ the leading coefficients of $V^k$ are uniformly bounded.
Every term involving a derivative of a coefficient of $V$ contains
a derivative of $g_t$ of order less than $k$. Thus these terms
contribute only $o(1)$ to the constant in \eqref{right}, and the
constant itself may be taken uniform. To obtain \eqref{left},
apply Cauchy's inequalities in complex time to $(V^k g_t)_{[\zeta]}$
on the circle of radius $c_1t/2$ about $2t-u$. On this circle
the depth is at least $c_2t$, so the same estimates with $u=t$
and $c=c_2$ give uniform constants in \eqref{left} as well.
If $K\subset W'\Subset W\Subset U_0$, then on the complement
of $W$ the estimate in \eqref{left} improves to $o(t^{-i}M(t))$
provided $\sigma$ is smaller than the gap in the order of
$M_{c_2}$ outside $W'$. Indeed the translated points there stay
outside $W'$ for small $t$.

We justify the estimate
\begin{equation}\label{middle}
 \int_\Omega\eta |(V^kg_t)_{[t]}|^2\ge c M(t)^2.
\end{equation}
Take neighbourhoods $W_1\Subset W_2\Subset U_0$ of $K$ with
$\eta=1$ on $W_2$. On $W_1$ write
\[
 \partial_{z_j}=\alpha_j V+Z_j,\qquad
 \alpha_j=\delta_{z_j}/(V\delta),\qquad Z_j\delta=0 .
\]
Multiply each $Z_j$ by a smooth cutoff supported in $W_2$ and
equal to one on $W_1$. For any of the resulting fields $Z$ and
any holomorphic $f$ in the chart, integration by parts gives
\[
 \int_{\Omega_{B_0t}}|Zf|^2
 =-\int_{\Omega_{B_0t}}\ol f\,
   \big([\ol Z,Z]f+(\Div\ol Z) Zf\big)
 \le C_Z\norm{f}_{0,W_2\cap\Omega_{B_0t}}
          \norm{f}_{1,W_2\cap\Omega_{B_0t}} .
\]
There is no boundary term since $Z\delta=0$, and
$\ol Z Zf=[\ol Z,Z]f$ by holomorphy. For $f$ a derivative of
$g_t$ of order $k-1$, the two norms are $o(M(t))$ and $O(M(t))$,
respectively. It follows that every term of the $k$-th differential
with a tangential argument has norm $o(M(t))$ on $W_1\cap\Omega_{B_0t}$.
The remaining term is a uniformly bounded multiple of $V^kg_t$
up to derivatives of lower order.

The norm of $g_t$ of order $k$ outside $W_1$ in $U\cap\Omega_{B_0t}$
is $o(M(t))$ by the strict decrease in order, for $\sigma$ small
enough. Consequently
$\norm{V^kg_t}_{0,W_1\cap\Omega_{B_0t}}\ge cM(t)$ with a
uniform $c>0$. By the choice of $B_0$ the backward flow $\Phi_{-t}$
takes $W_1\cap\Omega_{B_0t}$ into $W_2\cap\Omega$ for small $t$.
The change of variables now proves \eqref{middle} with a uniform
constant.

Put $R=V\delta/\ol{V\delta}$, $T=V-R\ol V$. Since $T\delta=0$,
\begin{equation}\label{parts}
 \int_\Omega\chi(Vf)\ol h
 =\int_\Omega\chi R f\,\ol{Vh}-\int_\Omega\Div(\chi T)f\,\ol h
\end{equation}
for holomorphic functions smooth up to the boundary in the
chart and smooth coefficients supported there. Volume elements
are omitted. Replacing $\chi$ by $\chi R^{-1}$ gives the reverse
identity
\[
 \int_\Omega\chi f\,\ol{Vh}
 =\int_\Omega\chi R^{-1}(Vf)\ol h
   +\int_\Omega\Div(\chi R^{-1}T)f\,\ol h .
\]
Consider
\[
 H(u)=\int_\Omega\eta\,
       \ip{(V^{2k}g_t)_{[2t-u]}}{(g_t)_{[u]}},\qquad 0\le u\le t.
\]
For fixed $t$ this function is continuous at zero. Continuity
of the inward translations in $L^2$ follows first for continuous
functions and then by density and the Jacobian bound in \eqref{flow}.
Since $V$ commutes with its flow, differentiation in real time
on a translated holomorphic function amounts to applying $V$.
For $u>0$ differentiate $j$ times and use the reverse identity
to transfer all derivatives of the second factor to the first.
Differentiation of the first factor contributes $-1$ and that
of the second contributes $R^{-1}$ to the leading multiplier.
Now use \eqref{parts} in the forward direction $k$ times. We get
\begin{align*}
 H^{(j)}(u)={}&\int_\Omega\eta R^k(R^{-1}-1)^j
  \ip{(V^{k+j}g_t)_{[2t-u]}}{(V^kg_t)_{[u]}}\\
 &+\sum_{i,l}\int_\Omega c_{il}
   \ip{(V^{k+i}g_t)_{[2t-u]}}{(V^lg_t)_{[u]}} .
\end{align*}
The fixed smooth coefficients in the sum are supported in
$\supp\eta$, $0\le i\le j$, $0\le l\le k$, $(i,l)\ne(j,k)$.
Indeed each derivative of a coefficient decreases $i$ or $l$.

Choose an integer $N>b'$. Suppose that $|R-1|<\epsilon$ on $K$
with $k\epsilon<1/2$. On a neighbourhood of $K$ the same bound
holds, so $\re R^k\ge1-k\epsilon>1/2$ there. On its complement
use the improved estimate in \eqref{left}, taking $\sigma$ smaller
than the corresponding gap. Equations \eqref{right}--\eqref{middle}
now give
\begin{align*}
 \re H(t)&\ge(c/2-o(1))M(t)^2,\\
 |H^{(j)}(u)|&\le(C_j\epsilon+o(1))t^{-j}(t/u)^{b'}M(t)^2
 \qquad(1\le j\le N).
\end{align*}
Indeed, $|R|=1$ and $|R^{-1}-1|=|R-1|$. In the sum of lower
order terms either $i<j$ gives a factor $t$ or $l<k$ gives
$o(1)$. Thus all constants multiplying $\epsilon$ are uniform.

Apply Taylor's formula at $t$ to $H(u_0)$ for $0<u_0<t$, and let
$u_0\downarrow0$. Since
\[
 \int_0^t u^{N-1}t^{-N}(t/u)^{b'}\,\dd u=\frac1{N-b'},
\]
we obtain $|H(0)-H(t)|\le(C'\epsilon+o(1))M(t)^2$.
We may therefore choose $\epsilon_0$ with $k\epsilon_0<1/2$
and $C'\epsilon_0<c/4$ before fixing $V$ and $\eta$. With these
fixed, take $\epsilon=\epsilon_0$ and choose $\sigma>0$ smaller
than $Q-C_0$ and the finitely many gaps in order used above.
The first inequality of \eqref{times} proves \eqref{lower}.
\end{proof}

When $K=\{a\}$ we may take $V=\sum(\nu_a)_j\partial_{z_j}$.
Here $V\delta(a)=1/2$. In particular $U_0=U$ may be a small
ball in a distance chart where the gradients of $\delta$ at any
two points have real scalar product greater than $3/4$. The
ball and the cutoff may be fixed before $k$ is chosen.

\section{Localisation of the Sobolev norms}\label{loc}

We begin the proof of Theorem~\ref{main}. Fix $k\ge1$ and denote
by $\mathcal P_k$ the monomials of degree at most $k$, including
the constant $1$. As in \cite[Section 4]{S}, we consider the vector
\[
 \bh=\big(J(P\circ F)\big)_{P\in\mathcal P_k},\qquad J=\det F'.
\]
Put $D_r=\{x\in D:d(x)>r\}$. By the change of
variables formula and Proposition~\ref{powers},
\[
 \int_{\{d<r\}}|\bh|^2\,\dd V
 \le Cm\operatorname{Vol}\{y\in G:s(y)<Cr^b\}\le C'r^b .
\]
On $u<d<2u$ the integral of the squares of the derivatives of
order $k$ is therefore at most $Cu^{b-2k}$. Indeed, apply the
interior estimates on balls of radius $u/4$ and interchange the
integrations. Summing over the dyadic intervals we obtain
\begin{equation}\label{layers}
 \bh\in L^2(D),\qquad \norm{\bh}_{k,D_r}\le Cr^{-k+b/2}.
\end{equation}

We localise the order of growth in $G$ by putting
\[
 \mu_k(y)=\inf_{U\ni y} e\big(r\mapsto\norm{\bh}_{k,D_r\cap F^{-1}(U)}\big),
 \qquad y\in\ol G ,
\]
where $U$ ranges over open neighbourhoods of $y$. Then $\mu_k$ is
upper semicontinuous, vanishes in $G$ by properness, and is
bounded above by $k-b/2$. We shall prove that $\mu_k$ vanishes
identically.

Suppose otherwise. Fix $0<a<\min\{b/8,\frac12\max \mu_k\}$.
There is a complex affine function $L$ with $|L'|\le1$ and
$-a<\ell:=\re L<0$ on $\ol G$ such that
\[
 Q:=\max_{\ol G}(\mu_k+\ell)>0
 \quad\text{is attained at a unique point }y_*\in\partial G.
\]
Indeed, apply the perturbation argument of Section~\ref{pair}
and add a real constant to obtain the required range of $\ell$.

Put $N_t=\log(1/t)$ and $\bg_t=e^{N_t L(F)}\bh$ for $0<t\le1$.
If $B$ is a linear functional on holomorphic $k$-jets at $x$,
applied componentwise, then
\begin{equation}\label{jetplus}
 |B\bg_t|\le C(1+|\log(r/t)|)^k
 e^{(N_t-N_r)\ell(F(x))}|B\bg_r|.
\end{equation}
To see this, replace $e^{(N_t-N_r)L}P$ by its Taylor polynomial
of degree $k$ at $F(x)$. Composition with $F$ and multiplication
by $Je^{N_r L(F)}$ leave the two $k$-jets equal. Expanding the
polynomial in the monomials of $\mathcal P_k$ gives \eqref{jetplus}.
The constant is independent of $B$. In particular the estimate
holds on the critical set. Since $\max_{\ol G}\ell<0$, we also have
\begin{equation}\label{smallweight}
 |B\bg_t|\le C_L\max\{1,t/r\}^{2a}|B\bg_r|.
\end{equation}

For $c>0$ and a nonempty closed set $S\subset\ol G$ it follows that
\begin{equation}\label{growth}
 \begin{split}
 e\big(t\mapsto\norm{\bg_t}_{k,D_{ct}\cap F^{-1}(S)}\big)
 &\le\max\{0,\max_S(\mu_k+\ell)\},\\
 e\big(t\mapsto\norm{\bg_t}_{k,D_{ct}}\big)&=Q .
 \end{split}
\end{equation}
Indeed, for each $y\in S$ choose a neighbourhood on which the
order for $\bh$ is less than $\mu_k(y)+\tau$ and the oscillation
of $\ell$ is less than $\tau$. Apply \eqref{jetplus} with $r=1$
on a finite subcover and let $\tau\downarrow0$. Conversely,
on a neighbourhood of $y_*$ on which $\ell>\ell(y_*)-\tau$, the
order for $\bh$ is at least $\mu_k(y_*)$. Interchanging $1$ and
$t$ in \eqref{jetplus} gives the reverse inequality in the second
line. Multiplying the distance parameter by $c$ does not change
the order for $\bh$.

We shall use the following consequence repeatedly. Put $K=L_{y_*}$.
If $W$ is a neighbourhood of $K$, then $F^{-1}(U)\subset W$
for some neighbourhood $U$ of $y_*$. This follows at once from
the definition of the closed graph and compactness. By
\eqref{growth}, the order of $\norm{\bg_t}_{k,D_{ct}\setminus W}$
is strictly smaller than $Q$.

We apply Lemma~\ref{positive} to $\bg_t$ on $\Omega=D$,
taking for $U$ a ball containing $\ol D$.
By \eqref{layers} and \eqref{smallweight} we may use
$C_0=0$ and $B=2a$. The field required in that lemma exists
by \eqref{normal}. Indeed, $2Vd(p)=\ip{V(p)}{\nu_p}$ on $K$,
so the ratio $Vd/\ol{Vd}$ can be made arbitrarily close to one
there while $|V|$ stays bounded and $\re Vd$ stays bounded away
from zero on a sufficiently small neighbourhood. Fix such a
field and a cutoff $\eta$ as in the lemma. We retain the notation
$\Phi$, $R=Vd/\ol{Vd}$ and $T=V-R\ol V$ from its proof. For
arbitrarily small $t$ we thus have
\[
 \re\int_D\eta\,\ip{(V^{2k}\bg_t)_{[2t]}}{\bg_t}
 \ge c\,t^{-2Q+2\sigma}.
\]

\section{The trace over the inverse images}\label{upper}

Take a neighbourhood $U$ of $y_*$ so small that $s$ is smooth
there and $F^{-1}(U)$ lies in the interior of $\{\eta=1\}$. Choose $\theta\in C^\infty_c(U)$
equal to one near $y_*$. Put
$\ba_t=(V^{2k}\bg_t)_{[2t]}$ and $\psi=1-\theta$. Then
\[
 \int_D\eta\,\ip{\ba_t}{\bg_t}=\int_{F^{-1}(U)}\ip{\ba_t}{\bg_t}\theta(F)
           +\int_D\eta\,\ip{\ba_t}{\bg_t}\psi(F).
\]
We estimate the first integral by changing variables. In the
second it is important to translate both factors together with
the cutoff, since there is as yet no bound for the derivatives
of $\psi\circ F$ at the boundary.

\subsection*{The integral near the maximum}
For $P\in\mathcal P_k$ denote the corresponding components by
$a_{P,t}$ and $g_{P,t}$. Put
$T_{P,t}=T_X(a_{P,t})$ on $U\cap G$. For fixed $t>0$ this
function is holomorphic and square integrable by \eqref{area}.
The contribution of $P$ to the first integral is
\begin{equation}\label{change}
 \int_{U\cap G} T_{P,t}(y)\,
        \theta(y)\ol{e^{N_tL(y)}P(y)}\,\dd V(y).
\end{equation}

Put $\rho=s$ on $U$. By \eqref{crude} with $C_0=0$ we have $|a_{P,t}(x)|\le C d(x)^{-2k-n}$. Choose an integer $M$
with $bM\ge2k+n$. Equations \eqref{area} and \eqref{power} give
\[
 \int_{U\cap G}\rho^{2M}|T_{P,t}|^2
 \le C\int_{F^{-1}(U)}d(x)^{2bM-4k-2n}\,\dd V(x)\le C'.
\]
Here we have used \eqref{area} with the weight $\rho^{2M}$,
which follows by integration of simple functions.
Since $\max_{\ol G}\ell<0$, all derivatives of the test function
in \eqref{change} through any fixed order are bounded independently
of $t$. Thus \eqref{test} bounds the first integral by a constant.

\subsection*{The integral away from the maximum}
Let $S=\ol G\cap\supp\psi$ and choose $Q_-,Q_+$ such that
\[
 \max\{0,\max_S(\mu_k+\ell)\}<Q_-<Q<Q_+,\qquad Q_-+Q_+<2Q .
\]
This is possible since the maximum is strict. Also $Q_-+2a<k$
by \eqref{layers}. We shall show that
\begin{equation}\label{away}
 \left|\int_D\eta\,\ip{\ba_t}{\bg_t}\psi(F)\right|
 \le C t^{-Q_+-Q_-}.
\end{equation}

Fix $P$ and write $A=a_{P,t}$, $B=\ol{g_{P,t}}\psi(F)$ and
$I(r)=\int_D\eta(AB)_{[r]}$. For a smooth $\chi$ supported in
$\supp\eta$ and small $r>0$,
\begin{equation}\label{identity}
 \frac{\dd}{\dd r}\int_D\chi(AB)_{[r]}
 =-\int_D\Div(\chi T)(AB)_{[r]}
  +\int_D\chi(1+R)(A\,\ol V B)_{[r]} .
\end{equation}
Indeed, $V+\ol V=T+(1+R)\ol V$. The flow commutes with $V$ and
$\ol V$ separately. Use tangential integration by parts for $T$
and holomorphy of $A$ for the last term. Thus $I^{(j)}(r)$ is
a sum of integrals of $(A\,\ol V^{\,l}B)_{[r]}$, $l\le j$,
against smooth coefficients independent of $r,t$.

For $l\le k$ we have
\begin{equation}\label{jetcut}
 |\ol V^{\,l}B(x)|\le C\,{\bf1}_{S}(F(x))\,|V^l\bg_t(x)|.
\end{equation}
In fact, at the fixed point $x$ only the derivatives in $\bar y$
of $\ol{P(y)}\psi(y)$ enter the chain rule, since $\ol V F=0$.
Replace this function by its Taylor polynomial in $\bar y$
alone through degree $l$ at $F(x)$. Its coefficients in powers
of $\bar y$ are uniformly bounded and vanish if $F(x)\notin S$.
After substitution and multiplication by $\ol{Je^{N_tL(F)}}$
this gives \eqref{jetcut}, even at a zero of $J$.

For $0<r\le r_1$ with $r_1$ small and fixed, we obtain on
$D\cap\supp\eta$
\begin{align*}
 \norm{A_{[r]}}_{L^2}&\le C(t+r)^{-k-Q_+},\\
 \norm{(\ol V^{\,l}B)_{[r]}}_{L^2}
    &\le C r^{-Q_-}\max\{1,t/r\}^{2a}\qquad(l\le k).
\end{align*}
For the first inequality apply Cauchy's estimate of order $k$
in complex time to $(V^k\bg_t)_{[z]}$ about $2t+r$ on a circle
of radius comparable to $t+r$. The remaining norm is bounded by
$C\norm{\bg_t}_{k,D_{c(t+r)}}$. Apply \eqref{smallweight} with
parameter $t+r$ and then \eqref{growth}. For the second use
\eqref{jetcut}, \eqref{flow} and \eqref{smallweight} with
parameter $r$, followed by \eqref{growth} on $S$.

For fixed $t$ the function $I$ is continuous at zero by $L^2$
convergence of the translates of $B$ and boundedness of $A$ up
to the boundary in the chart. Taylor's formula from $r_1$ to zero
with remainder of order $k$ now gives
\[
 |I(0)|\le C\left(1+
 \int_0^{r_1} r^{k-1-Q_-}(t+r)^{-k-Q_+}
             \max\{1,t/r\}^{2a}\,\dd r\right)
 \le C't^{-Q_+-Q_-}.
\]
Indeed, on $(0,t)$ the integral is at most
\[
 t^{-k-Q_++2a}\int_0^t r^{k-1-Q_--2a}\,\dd r
 =\frac{t^{-Q_+-Q_-}}{k-Q_--2a},
\]
where $Q_-+2a<k$. On $(t,r_1)$ the integrand is bounded by
$r^{-1-Q_+-Q_-}$. Summing over $P$ proves \eqref{away}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Choose $\sigma$ so small that $Q_++Q_-<2Q-2\sigma$.
The two upper bounds contradict \eqref{lower}. Therefore $\mu_k=0$
on $\ol G$ for every $k$. It follows by a finite covering that
$e(r\mapsto\norm{\bh}_{k,D_r})=0$. Given a fixed polynomial $P$
and $l\ge0$, choose $k>l$ at least as large as its degree. By
\eqref{orderloss} the function $J(P\circ F)$ belongs locally to
$W^{l,2}$ up to the boundary. Since $l$ was arbitrary, Sobolev
embedding gives $J(P\circ F)\in C^\infty(\ol D)$. The division
argument of Section~\ref{distances} completes the proof.
\end{proof}

\section{Local traces and their derivatives}\label{jets}

We turn to the proof of Theorem~\ref{continuous}. In this and the next
three sections we assume that $F$ has a continuous
extension to $\ol D$. By properness $F(\partial D)\subset\partial G$.
Let $S_F$ be the set of points of $\partial D$ where $F$ is not
smooth on any relative neighbourhood in $\ol D$. This is a closed
set. We shall compare it with another closed set defined by
the local traces of Section~\ref{distances}.

By continuity $L_q=\{p\in\partial D:F(p)=q\}$. These are
exactly the limits of entries of $X(y)$ as $y\to q$.
If $p\in L_q$ is isolated, choose a small ball about $p$ whose
closure meets $L_q$ only at $p$. Near $q$ its sphere separates
a group $Y(y)$ of constant positive length $d_0$, and all the
entries tend to $p$. This follows by compactness, \eqref{move}
and connectedness of a small one-sided neighbourhood of $q$.

Call $p\in\partial D$ regular for the traces if it is isolated
in $L_{F(p)}$ and for its group $Y$ all $T_Y(P)$, $P$ polynomial,
are smooth up to the boundary in a common neighbourhood of $F(p)$.
Let $S_T$ be the complement of this set in $\partial D$.

\subsection*{A determinant}
For a group of length $d_0$ and a complex linear form $\lambda$
write $S_P=\prod_{x\in Y}P(x)$ and
\[
 H_\lambda=\det\left[T_Y(\lambda^{i+j})\right]_{0\le i,j<d_0}.
\]
Li's identity \cite[(2.13)]{Li} is
\begin{equation}\label{li}
 H_\lambda S_P^h
 =\det\left[T_Y(\lambda^{i+j}P^h)\right]_{0\le i,j<d_0}
 \qquad(h\ge0).
\end{equation}
Indeed, at a regular value the matrix is the product of the
Vandermonde matrix in $\lambda(x)$, the diagonal matrix with
entries $P(x)^h/J(x)$ and the transpose of the first matrix.
In particular $H_\lambda$ is the squared Vandermonde determinant
times $\prod_{x\in Y}1/J(x)$.

We need a uniform version of the nonvanishing estimate in
\cite[pp.~15--16]{Li}. There are $B_0>0$ and finitely many unit
forms such that for every $y'$ with $s(y')$ comparable to a small
number $r$ there is a regular value $w\in B(y',r^2)$ where, for
one of the forms and every group,
\begin{equation}\label{lowerdet}
 |H_\lambda(w)|\ge c r^{B_0}.
\end{equation}
In fact, take $L>2n$. The image of $\{|J|\le r^L\}$ has volume
at most $r^{2L}\operatorname{Vol}(D)$. Choose $w$ outside this image.
By \eqref{power} every preimage has distance at least $cr^{1/b}$
from the boundary. On smaller balls of this radius the first
and second derivatives of $F$ are bounded by $Cr^{-1/b}$ and
$Cr^{-2/b}$. The least singular value of $F'$ at a preimage is
at least $cr^{L+(n-1)/b}$. Taylor's formula between two preimages
therefore gives separation at least $cr^{L+(n+1)/b}$, also valid
if the second point lies outside the ball. Each $|1/J|$ is at
least $cr^{n/b}$. A finite set of forms suffices to preserve
all pairwise separations up to a constant by the compactness
argument of \eqref{match}. Since $H_\lambda$ contains the square
of the Vandermonde determinant, \eqref{lowerdet} follows, for
example with
\[
 B_0=mn/b+m(m-1)\big(L+(n+1)/b\big).
\]

At a point regular for the traces take $y'=q+r\nu_q$, $q=F(p)$.
By \eqref{lowerdet}, along a sequence $r\to0$ one fixed
$H_\lambda$ has modulus at least $cr^{B_0}$ at points within
$r^2$ of $y'$. This excludes flatness at $q$. By \eqref{li}
the products $H_\lambda S_P^h$ are smooth for every $h\ge0$.
Division gives smoothness of $S_P$ near $q$. Taking finitely many affine $P$ and
interpolating gives smoothness of $\Pi_{d_0}(Y)$. Thus $Y$ extends
continuously there by \eqref{match}. At each nearby boundary
point its distinct entries give exactly the boundary fibre in
the original ball, so they are isolated. Smaller separated groups
also have smooth coefficients and traces. To see this, choose a
linear form separating the distinct limiting entries and use
disjoint circles around their projections. Integrating the
logarithmic derivative of the characteristic polynomial, multiplied
by powers of the variable, gives the power sums in each circle.
The same is true for forms in an open set, so polynomial
interpolation recovers the coefficients of each group. For the
weighted traces integrate instead
\[
 \sum_{x\in Y}\frac{P(x)}{J(x)(T-\lambda(x))}.
\]
After multiplication by $\prod_{x\in Y}(T-\lambda(x))$, its
numerator has coefficients which are sums of products of
symmetric coefficients and $T_Y(P\lambda^j)$. Hence its contour
integrals are smooth, on a neighbourhood independent of $P$.
Using continuity of $F$ to restrict the source neighbourhood,
we conclude that $S_T$ is closed.

\subsection*{Local orders}
Keep the notation $\mathcal P_l$ of Section~\ref{loc} and put
$d_k=m(k+1)-1$. For a regular value $y$, an open set
$U\subset\C^n$ and $\tau>0$, set
\[
 M_{k,U,\tau}(y)=\max_Y
  \left|j^k\big(T_Y(P)\big)_{P\in\mathcal P_{d_k}}(y)\right|,
\]
where $Y$ ranges over nonempty subgroups of $X(y)$ contained in
$U$ and at distance at least $\tau$ from the remaining entries.
The full group is allowed, and an empty maximum is zero. The
jets are taken by local continuation at $y$. These measurable
functions may be defined arbitrarily on the critical values.
Put $G_r=\{s>r\}$ and
\begin{equation}\label{qdef}
 q_k(p)=\inf_{U\ni p}\ \sup_{\tau>0}
 e\left(r\mapsto\norm{M_{k,U,\tau}}_{L^2(G_r)}\right),
 \qquad p\in\ol D .
\end{equation}
This function is upper semicontinuous.

We give the interpolation details used below. At a regular $y$
a derivative through order $k$ of $T_Y(f)$ is a linear functional
of the jets of $f$ through order $k$ at the entries. At $d_0$
points these jets of a holomorphic function on a neighbourhood
of their convex hull can be reproduced by a polynomial of degree
$d_0(k+1)-1$. Its coefficients are bounded by a constant times
the supremum of the derivatives through that degree on the hull.
Here and below the points stay in a fixed ball.

Indeed, list the points $a_0,\ldots,a_l$ with $k+1$ repetitions
each. Use the polynomial
\[
 f(a_0)+\sum_{j=1}^l\int_{[a_0,\ldots,a_j]}
      D_{x-a_0}\cdots D_{x-a_{j-1}} f .
\]
Here $D_v$ is directional differentiation and the integral
uses barycentric parameters on the standard simplex with mass
$1/j!$, also for repeated vertices. The remainder is the analogous
integral of order $l+1$ with $x$ as last vertex. This follows by
telescoping the identity
\[
 \int_{[a_0,\ldots,a_{j-1},x]}h-
 \int_{[a_0,\ldots,a_{j-1},a_j]}h
 =\int_{[a_0,\ldots,a_j,x]}D_{x-a_j}h ,
\]
obtained by integrating in the last barycentric variable with
the sum of the last two parameters fixed. For $j=0$ it is the
fundamental theorem of calculus. At a listed point $a$ the
remainder contains $k+1$ factors $D_{x-a}$ and hence vanishes
through order $k$. This is the simplex formula for Kergin
interpolation \cite{MM}.

A group separated by $\tau$ can be selected by a polynomial
equal to one on the group and zero on the others, with derivatives
of orders $1,\ldots,k$ zero at every entry and coefficients
bounded in terms of $\tau,k$. Project by a unit linear form
preserving distances between the two groups up to a constant.
In Newton interpolation put the two groups in successive blocks.
Keep equal projections together and repeat each distinct node
$k+1$ times. Divided differences of positive order within either
block vanish. In every mixed divided difference the first and
last nodes belong to different blocks, so their distance is at
least $c\tau$. This gives the required bound on the coefficients.

Let $L$ be complex affine, $\ell=\re L$, and set
\[
 g_t=\big(T_X(e^{N_tL}P)\big)_{P\in\mathcal P_{d_k}},\qquad
 N_t=\log(1/t).
\]
The following estimates are pointwise at regular values. Put
$C_N=C(1+|N|)^{d_k}$. On any group,
\begin{equation}\label{inter}
 |j^k(T_Y(e^{NL}P))_P|
 \le C_N\exp(\max_Y N\ell)\,|j^k(T_Y(P))_P|,\qquad N\in\R .
\end{equation}
Indeed, apply the simplex formula to $e^{NL}P$ and use affinity
of $\ell$. The same argument compares weights $N_t,N_u$, by
retaining the common factor $e^{N_uL}$ in all jets. This gives
\eqref{compare} for the full group with some $B$, first at regular
values and then everywhere by continuity. Conversely, for a group
separated by $\tau$,
\begin{equation}\label{rev}
 |j^k(T_Y(P))_P|
 \le C_{\tau}C_{N_t}\exp(-N_t\min_Y\ell)\,|j^k g_t|.
\end{equation}
Interpolate $e^{-N_tL}P$ first on the group, multiply by its
selector and interpolate the resulting polynomial on the whole
tuple to reduce its degree to $d_k$. Multiply finally by
$e^{N_tL}$. All polynomial coefficients used at $y$ are frozen
when evaluating the jet there.

Taking $t=1$ in \eqref{rev} and using \eqref{area} and interior
estimates gives $0\le q_k\le k$. The same selection on a fixed
local group with smooth traces shows $q_k=0$ off $S_T$. Indeed,
by continuity of $F$ each group in a sufficiently small source
ball lies in that fixed local group and its parameter remains in
a smaller target chart. Apply \eqref{rev} at $t=1$ with the
fixed local group in place of $X$. Its size is at most $m$, so
the same degree $d_k$ suffices. For interior points use properness and
interior estimates.

\begin{lem}\label{order}
If $Q=\max_{\ol D}(q_k+\ell)>0$, then
$e(t\mapsto\norm{g_t}_{k,G_{ct}})=Q$ for each $c>0$.
If the maximum is attained only at $p_*$, the order strictly
decreases on deleting any neighbourhood of $F(p_*)$ in $\ol G$.
\end{lem}
\begin{proof}
For a closed $B'\subset\ol G$ cover $F^{-1}(B')\subset\ol D$
by finitely many open sets in \eqref{qdef} on which the indicated
supremum is within $\epsilon$ of the order at the chosen centre
and $\ell$ oscillates by less than $\epsilon$. Choose $\tau>0$
so that $m\tau$ is smaller than a Lebesgue number of this cover.
For each regular value in $B'$ join entries at distance less than
$\tau$ and take the connected components of the resulting graph.
Each component has diameter less than $m\tau$ and is at distance
at least $\tau$ from the others. Thus it is admissible in one
of the chosen sets, with the same $\tau$ for all these values.
Summing \eqref{inter} and letting $\epsilon\to0$ gives the upper
bound $\max(0,\max_{F^{-1}(B')}(q_k+\ell))$ for the order on
$G_{ct}\cap B'$.
For the reverse inequality take a small neighbourhood of a
maximiser on which $\ell$ differs from its value there by less
than $\epsilon$. Choose a fixed gap in \eqref{qdef} giving an order
at least $q_k(p_*)-\epsilon$ and apply \eqref{rev}. Constant
rescaling of $t$ in the unweighted norm does not affect its order.
If $q_k(p_*)=0$, a fixed group over an interior ball with an
entry near $p_*$ gives a positive lower bound for the unweighted
norm, by taking a singleton at a regular value. This proves the
claim.
\end{proof}

\section{Growth of the traces at singular points}\label{high}

\begin{lem}\label{loss}
Let $p\in S_T$. In every neighbourhood of $p$ there are a point
$p_0\in S_T$ and a number $B_1$ such that
\[
 q_k(p_0)\ge k-B_1
\]
for all sufficiently large $k$. If $p$ is nonisolated in
$L_{F(p)}$, one may take $p_0=p$ and any $B_1>mn+B_0+1$.
\end{lem}

\begin{proof}
First suppose that $p$ is nonisolated in $L_q$, $q=F(p)$.
Fix $B_1>mn+B_0+1$. If $q_k(p)<k-B_1$ for some $k>B_1$, there
is a neighbourhood $U$ of $p$ such that for each fixed $\tau>0$
\[
 \norm{M_{k,U,\tau}}_{L^2(G_r)}\le C_\tau r^{-k+B_1}.
\]
Take $a>0$ with $B(p,5a)\subset U$. For $y$ near $q$ put
$r=s(y)$. Choose a sphere about $p$ of radius between $2a$
and $3a$ at distance at least $a/(3m+3)$ from every entry of
$X(y)$. By \eqref{move} we can fix $c>0$, $4c<1/2$, so small that
\[
 d_{\rm sym}(X(y),X(z))<a/(6m+6)\qquad(z\in B(y,4cr)).
\]
The sphere then separates the inner group $Y$ throughout this
ball. Its entries lie in $U$, and their distances from the other
entries are at least $\tau=a/(3m+3)$. In particular, the same
$\tau$ works for all $y$ and all the spheres just chosen.
We need only consider nonempty inner groups.

For $P\in\mathcal P_{d_k}$ the submean inequality, \eqref{area}
and the estimate just obtained, with $r/2$ in place of $r$, give
on $B(y,2cr)$
\[
 |T_Y(P)|\le C r^{-n},\qquad |D^k T_Y(P)|\le C r^{-n-k+B_1}.
\]
Thus on $B(y,cr)$ each trace differs from its Taylor polynomial
of degree $k-1$ at $y$ by at most $Cr^{B_1-n}$.

Write $d_0$ for the length of $Y$. Fix an affine $P$ and take
$h=d_0(k-1)+1$. Consider the holomorphic function
\[
 f(z)=H_\lambda(z)\big(S_P(z)-S_P(y)\big)^h .
\]
Expand the power by the binomial formula and apply \eqref{li}.
The result is a linear combination, with bounded coefficients,
of determinants of traces. Only polynomials of degree at most
\[
 h+2d_0-2=d_0(k+1)-1\le d_k
\]
occur in their entries. Replace each entry by its Taylor polynomial
of degree $k-1$ at $y$. Both the entry and its polynomial are
$O(r^{-n})$ on $B(y,cr)$, and the difference is $O(r^{B_1-n})$.
Replacing one column at a time therefore gives a polynomial $A$
such that
\[
 \deg A\le d_0(k-1)=h-1,\qquad
 \sup_{B(y,cr)}|f-A|\le C r^{B_1-nd_0}.
\]
Since $f$ vanishes to order at least $h$ at $y$, the Taylor
polynomial of $f-A$ of degree $h-1$ at $y$ is $-A$.
Cauchy's inequalities after the substitution $z=y+cr\zeta$ give
the same bound, up to a constant, for $A$ on $B(y,cr/2)$ and
hence for $f$ there.

For $y'\in B(y,cr/4)$ take $w\in B(y',r^2)$ and $\lambda$ as in
\eqref{lowerdet}. The estimates just proved are uniform over
the finite set of forms. For small $r$ we have $w\in B(y,cr/2)$,
so division by $|H_\lambda(w)|$ gives
\[
 |S_P(w)-S_P(y)|^h\le C r^{B_1-nd_0-B_0}.
\]
Since $S_P$ is bounded, its derivative on $B(y,cr/2)$ is $O(1/r)$.
It follows that
\[
 |S_P(y')-S_P(y)|\le C\big(r+r^{(B_1-nd_0-B_0)/h}\big).
\]
Recovering the symmetric coefficients from finitely many affine
$P$ and applying \eqref{match}, we obtain
\begin{equation}\label{short}
 d_{\rm sym}(Y(y'),Y(y))\le C s(y)^\gamma
 \quad\text{for } |y'-y|<c s(y)/4
\end{equation}
with a common exponent for all the spheres. For instance we can take
\[
 \gamma=\min_{1\le j\le m}\left\{\frac1j
 \min\left(1,\frac{B_1-nj-B_0}{j(k-1)+1}\right)\right\}>0 .
\]

We explain how to pass from \eqref{short} to a bound on the
number of points of $L_q$ near $p$. In boundary graph coordinates
$(v,h)$, where $h$ is the height above the graph, $s$ is comparable
to $h$ and the coordinate change is bi-Lipschitz. For small $u$
join two points of $G\cap B(q,u)$ by raising their heights in
geometric progression of ratio $1+\epsilon$ to $\Lambda u$, shortening
the last step if necessary. Join the raised points at constant
height in a bounded number of steps. For fixed $\Lambda$ sufficiently
large and $\epsilon>0$ sufficiently small the resulting chain
$y_0,\ldots,y_N$ satisfies
\[
 |y_{i+1}-y_i|<\tfrac c4\min\{s(y_i),s(y_{i+1})\},\qquad
 \sum_{i=0}^N s(y_i)^\gamma\le C u^\gamma .
\]
The second inequality follows by summing two geometric series.

Start with $x_0\in X(y_0)\cap B(p,a)$. At $y_i$ choose the sphere
anew. As long as $x_i\in B(p,2a)$ it belongs to the inner group,
and \eqref{short} gives $x_{i+1}\in X(y_{i+1})$ with
$|x_{i+1}-x_i|\le Cs(y_i)^\gamma$. For $u$ so small that the
total displacement is less than $a$, we can continue to the
last point of the chain. Fix $y_N=y\in G\cap B(q,u)$. For any
$x\in L_q\cap B(p,a)$ let $y_0\to q$ with $x_0\to x$. We obtain
\[
 \dist(x,X(y))\le C u^\gamma\qquad(x\in L_q\cap B(p,a)).
\]
Since $p$ is nonisolated, we can choose $m+1$ distinct such
points. For small $u$ the closed balls of radius $Cu^\gamma$
about them are pairwise disjoint. Each must contain an entry
of $X(y)$, which has length $m$.
This contradiction proves the assertion in the nonisolated case.

Now suppose that $p$ is isolated in $L_q$. Choose its group $Y$
in a ball with closure in the prescribed neighbourhood of $p$.
Shrink the target chart so that the entries stay in a smaller
ball. Since $p\in S_T$, there are a polynomial $P$, an integer
$l$ and a boundary point $y_0$ in this chart such that
$T_Y(P)\notin W^{l,2}(V\cap G)$ for every sufficiently small
neighbourhood $V$ of $y_0$. Otherwise local Sobolev embedding
at each boundary point would give smoothness of every trace
on the common chart.

The compact set of limits of entries of $Y$ at $y_0$ lies in
the prescribed neighbourhood of $p$. If it is infinite, apply
the first part at an accumulation point. Otherwise split $Y$
near $y_0$ by balls with disjoint closures about these limits.
Since the sum is finite, one of the resulting traces $T_Z(P)$
still fails the same Sobolev condition. The entries of $Z$ tend
to a single point $p_0\in S_T$ and are separated from the other
entries of $X$ by a fixed $\tau>0$. Given $U\ni p_0$, take
$V\ni y_0$ so small that $Z(y)\subset U$ on $V\cap G$. For
$d_k\ge\deg P$ we have
\[
 \norm{T_Z(P)}_{k,V\cap G_r}\le C_P\norm{M_{k,U,\tau}}_{L^2(G_r)} .
\]
By \eqref{orderloss} the order on the left is at least $k-l$
for $k>l$, independently of $U$. Thus \eqref{qdef} gives
$q_k(p_0)\ge k-l$ for all sufficiently large $k$.
\end{proof}

\section{A maximum on the singular set}\label{max}

Write $S=S_F\cup S_T$. Suppose it is nonempty. Choose a complex
affine $L_0$ such that $\ell_0=\re L_0$ has a unique maximum on
$S$, attained at $p$, and $\ell_0(p)=0$.

\begin{prop}\label{exclude}
The point $p$ does not belong to $S_T$.
\end{prop}
\begin{proof}
Suppose $p\in S_T$. Choose a ball $U$ about $F(p)$ as in
Lemma~\ref{positive} for $\Omega=G$, and $0\le\eta\le1$ smooth
of compact support in $U$, identically one near $F(p)$. Take a
neighbourhood $W$ of $p$ whose closure in $\ol D$ maps into the
interior of $\{\eta=1\}$. Choose $\epsilon>0$ with
$\ell_0\le-8\epsilon$ on $S\setminus W$. By Lemma~\ref{loss}
there are $p_0\in S_T$ with $\ell_0(p_0)>-\epsilon$ and $B_1$
such that $q_k(p_0)\ge k-B_1$ for all large $k$.

Fix $M>0$ with $H=M\epsilon>B_1+2$ and let
$R=1+M\max_{\ol D}|\ell_0|$. Choose $k$ sufficiently large that
$k-2H>R+2$ and the estimate at $p_0$ holds. Perturb $ML_0$
by a linear form of modulus less than one on $\ol D$, obtaining
$L$, so that $q_k+\ell$, $\ell=\re L$, has a unique maximiser
$p_*$. Then
\begin{equation}\label{choice}
 k-2H\le Q:=q_k(p_*)+\ell(p_*)\le k+1,\qquad
 p_*\in S_T\cap W.
\end{equation}
Indeed, use the lower bound at $p_0$, the bound $q_k\le k$,
and $q_k=0$ off $S_T$.

Take the vector $g_t$ of Section~\ref{jets} for this $L$.
By Lemma~\ref{order} the required order on $U$ is $Q$, with
strict decrease off each neighbourhood of $a=F(p_*)$.
By \eqref{area} we may use $C_0=R$ in \eqref{l2}. Applying
\eqref{area} to the difference of two weights gives continuity
of $t\mapsto g_t$ in $L^2(G)$ for $t>0$. By the interior estimates
this map is continuous also in the topology of locally uniform
convergence.
Apply Lemma~\ref{positive} with the constant field $\nu_a$.
With $A_{P,t}$ denoting the
components of $A_t$, the integral in \eqref{lower} becomes
\begin{equation}\label{inverseint}
 \sum_{P\in\mathcal P_{d_k}}\int_D
 \eta(F(x))\,J(x)A_{P,t}(F(x))\,\ol{e^{N_t L(x)}P(x)}\,\dd V(x)
\end{equation}
by the change of variables. Integrands containing a cutoff are
understood to be zero off its support.

Choose a smooth function $\chi$ on $\ol D$, equal to one near
$S_F\setminus W$, supported where $\ell_0<-7\epsilon$.
Then $(1-\chi)\eta(F)$ is smooth on $\ol D$, since $\eta(F)$
is constant near $\ol W\cap\ol D$. On the support of this
function \eqref{crude}, Cauchy's inequalities and \eqref{power}
give
\[
 |J(x)A_{P,t}(F(x))|\le C t^{-R}d(x)^{-n-A(2k+n)} .
\]
This holomorphic factor is locally square integrable up to the
boundary for fixed $t$, by change of variables. Hence by
\eqref{test} the part of \eqref{inverseint} with $1-\chi$ is
bounded by $C t^{-2R}(1+N_t)^C$. Here the derivatives of the
exponential through any fixed order cost at most a polynomial
in $N_t$ times $t^{-R}$.

On the support of $\chi$ the exponential has modulus at most
$t^{7H-1}$. The $L^2$ norm of $J A_{P,t}(F)$ over the preimage
of $\supp\eta$ is at most $\sqrt m$ times the $L^2$ norm of
$A_{P,t}$ there in the target. Thus \eqref{crude} bounds the
remaining part by $C_\sigma t^{-k-Q-\sigma+7H-1}$. We obtain
\begin{equation}\label{contr}
 c' t^{-2Q+2\sigma}
 \le C_\sigma\big(t^{-2R}(1+N_t)^C+t^{-k-Q-\sigma+7H-1}\big)
\end{equation}
along a sequence tending to zero. This is impossible for small
$\sigma>0$ since $Q>R+2$ and $Q-k+7H-1\ge5H-1$.
\end{proof}

\section{A local maximum principle for \texorpdfstring{$S_F$}{the singular set of F}}\label{forward}

Suppose $p\in S_F\setminus S_T$, $q=F(p)$. Take the local group
$Y$ of length $d_0$ tending to $p$. As proved in Section~\ref{jets},
its symmetric coefficients are smooth near $q$. We write $Y(y)$
also for the limiting tuple at a boundary point $y$ in this chart.

\begin{prop}\label{local}
Let $h$ be complex affine on $\C^n$ and $g$ holomorphic on the
intersection of $G$ with a neighbourhood of $q$, smooth up to
the boundary there. The function
\[
 u(x)=\re\big(h(x)+g(F(x))\big)
\]
cannot have a strict local maximum at $p$ on $S_F$.
\end{prop}

\begin{proof}
Suppose there is such a maximum. We argue by induction on $d_0$.
Choose a small closed ball about $p$ in the region of strict
maximality, disjoint from $S_T$, so that for $x$ in its
intersection with $\partial D$ the point $x$ belongs to
$Y(F(x))$. This is possible by continuity and the separation
of the group.

Suppose first that arbitrarily close to $p$ there is $x\in S_F$
for which $Y(F(x))$ contains two distinct points. This case
requires $d_0>1$. Choose such an $x$ in the ball with $u(x)$
greater than the maximum on the intersection of $S_F$ with
its sphere, using $-\infty$ for an empty intersection. For some
linear form $\lambda$ and some $2\le j\le d_0$ the function
\[
 \Delta(y)=\sum_{z\in Y(y)}
 \left(\lambda(z)-\frac1{d_0}\sum_{w\in Y(y)}\lambda(w)\right)^j
\]
is nonzero at $F(x)$. Indeed, choose $\lambda$ separating the
distinct entries and use Newton's identities. These identities
also show that $\Delta$ is holomorphic and smooth up to the boundary.
At any tuple consisting of a single repeated point it vanishes.

On the part of $S_F$ in the closed ball maximise
\[
 u+\alpha\log|\Delta\circ F|+\re l ,
\]
where $\log 0=-\infty$. First choose $\alpha>0$ small enough to
retain the strict inequality between the value at $x$ and the
supremum on the sphere, using boundedness from above of the
logarithm. Then choose a sufficiently small complex linear $l$
to make the maximum unique, as in Section~\ref{pair}. The new
point $p'$ is interior to the ball and $\Delta(F(p'))\ne0$.
A branch of $\log\Delta$ is holomorphic and smooth up to the
boundary near $F(p')$. Thus the function has the required form
there with $h+l$ and $g+\alpha\log\Delta$. The group belonging
to $p'$ has length strictly less than $d_0$. This contradicts
the induction hypothesis.

It remains to consider the case, including $d_0=1$, in which
\begin{equation}\label{coincide}
 Y(F(x))=[x,\ldots,x]\quad\text{for all } x\in S_F\text{ near }p.
\end{equation}
The function
\[
 H_0(y)=g(y)+\frac{1}{d_0}\sum_{z\in Y(y)}h(z)
\]
is holomorphic and smooth up to the boundary. Its real part
composed with $F$ agrees with $u$ on $S_F$ near $p$. Replacing $H_0$ by $H_0-\re H_0(q)$, put $w_0=\re H_0(F)$ with $w_0(p)=0$.

Take a ball $U$ about $p$ as in Lemma~\ref{positive}, now for
$\Omega=D$, with $\ol U\cap\ol D$ mapped into the chart of $H_0$.
We take it so small that \eqref{coincide} holds on $S_F\cap\ol U$,
$w_0<0$ there except at $p$, and $\ol U\cap L_q=\{p\}$.
Choose $0\le\eta\le1$ smooth, compactly supported in $U$, equal
to one near $p$. Choose $0\le\theta\le1$ smooth in the target,
equal to one near $q$ and supported so close to $q$ that over
its support all the entries of $Y$ lie in a fixed compact subset
of $U$ where $\eta=1$, and no other entries lie in $\ol U$.
This follows by compactness and separation. Then
\[
 \psi=\eta-\theta(F)\quad\text{on }\ol U\cap\ol D
\]
has support away from $\partial U$ and vanishes on a neighbourhood
$W$ of $p$ where $\eta=1$. Fix $\epsilon>0$ so that
$w_0\le-8\epsilon$ on $(S_F\cap\ol U)\setminus W$.

\medskip\noindent\textit{Growth in the source.}
For $x\in\ol D$ set
\[
 f_k=(J\,P(F))_{P\in\mathcal P_k},\qquad
 r_k(x)=\inf_{O\ni x}e(t\mapsto\norm{f_k}_{k,O\cap D_t}),
 \qquad D_t=\{d>t\}.
\]
As before, $r_k$ is upper semicontinuous, lies between zero and
$k$ by the area formula and interior estimates, and is zero off
$S_F$.

There are $x_0\in S_F\cap W$ with $w_0(x_0)>-\epsilon$ and a
fixed integer $l$ such that $r_k(x_0)\ge k-l$ for all large $k$.
To see this take a neighbourhood of $p$ in $W$ where
$w_0>-\epsilon$. If every $J P(F)$ were smooth there, the
division argument of Section~\ref{distances} would imply smoothness
of $F$ at $p$. Thus by Sobolev embedding some fixed $J P(F)$ fails
to be locally in
$W^{l,2}$ at a point $x_0$ of this neighbourhood for some $l$.
Apply \eqref{orderloss} to obtain the assertion.

Take $M>0$ with $H=M\epsilon>l+2$ and set
$R=1+M\max|\re H_0|$ on a compact part of the target chart
containing $F(\ol U\cap\ol D)$ and $\supp\theta\cap\ol G$ in
its relative interior. Take $k$ so large that $k-2H>R+2$ and
$r_k(x_0)\ge k-l$. Let $L=MH_0+l_1$, with $l_1$ a complex
linear form of modulus less than one there. Write $w=\re L(F)$.
As in \eqref{choice},
\[
 k-2H\le Q:=\max_{\ol U\cap\ol D}(r_k+w)\le k+1 ,
\]
and all maximisers belong to $S_F\cap W$ (we take $W\Subset U$).
Choose $l_1$ so that all have the same image by $F$, using
$b=F$ in Section~\ref{pair}. By \eqref{coincide} there is just
one maximiser $a$.

In a neighbourhood of $\ol U$ in $D$ consider
\[
 g_t=\big(J e^{N_t L(F)}P(F)\big)_{P\in\mathcal P_k}.
\]
For $0<t,u\le1$ we have
\begin{equation}\label{weights}
 |j^k g_t(x)|\le C(1+|N_t-N_u|)^k
 e^{(N_t-N_u)w(x)} |j^k g_u(x)|\qquad (x\in U\cap D).
\end{equation}
Indeed, in the variable $y$ take the Taylor polynomial of
$e^{(N_t-N_u)L(y)}P(y)$ of degree $k$ at $F(x)$. Its coefficients
have the indicated bound. Composition with $F$ and multiplication
by $J e^{N_uL(F)}$ preserve equality of the jets at $x$.
This proves \eqref{compare}. Taking one parameter equal to one
in both directions compares $|j^k g_t|$ to
$t^{-w}|j^k f_k|$ up to powers of $1+N_t$.

It follows that the order on $U\cap D_{ct}$ is $Q$ for every
$c>0$ and drops strictly outside each neighbourhood of $a$.
For the upper bound cover the relevant compact set by finitely
many neighbourhoods in the definition of $r_k$ on which $w$
has arbitrarily small oscillation. For the lower bound use a
neighbourhood of $a$ contained in $U$, where $w$ is arbitrarily
close to $w(a)$, and the reverse estimate in \eqref{weights}.
Here $r_k(a)>0$ since $Q>R$. Finally \eqref{l2} holds with
$C_0=R$ since $J\in L^2(D)$.

\medskip\noindent\textit{The integral in the source.}
Apply Lemma~\ref{positive} with the constant field $\nu_a$. In \eqref{lower}
write $\eta=\theta(F)+\psi$ on $U\cap D$. By the choice of
$\theta$, the first part becomes
\[
 \sum_{P\in\mathcal P_k}\int_G
 T_Y(A_{P,t})(y)\,\theta(y)\,\ol{e^{N_t L(y)}P(y)}\,\dd V(y).
\]
The traces are holomorphic and locally square integrable up to
the boundary near the support of $\theta$, by \eqref{area}.
For $bN\ge2k+n$, \eqref{area}, \eqref{power} and \eqref{crude}
give on a slightly enlarged support
\[
 \norm{s^N T_Y(A_{P,t})}_{L^2}
 \le C\norm{d^{bN} A_{P,t}}_{0,U'\cap D}
 \le C' t^{-R}
\]
with $U'\Subset U$ containing all the relevant entries.
By \eqref{test} this part is bounded by $Ct^{-2R}(1+N_t)^C$.

Take a smooth cutoff $\chi$ equal to one near
$\supp\psi\cap S_F$, supported in $U$ where $w_0<-7\epsilon$.
On its support the exponential is bounded by $t^{7H-1}$.
By Cauchy--Schwarz, $J\in L^2(D)$ and \eqref{crude}, the term
with $\chi\psi$ is at most $C_\sigma t^{-k-Q-\sigma+7H-1}$
in modulus. The functions
\[
 (1-\chi)\psi\,\ol{J e^{N_t L(F)}P(F)}
\]
vanish near $S_F$ and their $C^N$ norms, for each fixed $N$,
are bounded by $Ct^{-R}(1+N_t)^N$. Apply \eqref{test} directly
to $A_{P,t}$, using \eqref{crude}. The resulting bound is again
$Ct^{-2R}(1+N_t)^C$. Thus we have \eqref{contr} with the present
parameters, the same contradiction as before. This completes
the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{continuous}]
If $S$ were nonempty, Proposition~\ref{exclude} would place
the point $p$ chosen in Section~\ref{max} in $S_F\setminus S_T$.
Apply Proposition~\ref{local} with $h=L_0$ and $g=0$. This
contradiction proves $S_F=S_T=\varnothing$. In particular $F$
is smooth. For each $q\in\partial G$ the compact fibre $L_q$
consists of isolated points and is therefore finite. The local
groups account for all inverse images near $q$ by compactness.
Their lengths add up to $m$, and multiplying their characteristic
polynomials gives the smooth extension of $\Pi_m(X)$.
These coefficients are Lipschitz on $\ol G$, as is seen in
smooth boundary charts and then by compactness. The asserted
estimate and the extension of $X$ follow from \eqref{match}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{equiv}]
A smooth extension is locally Lipschitz and maps the boundary
into $\partial G$ by properness. Thus \textup{(1)} implies \textup{(5)}.
Under \textup{(5)} the limit $q_p$ exists at every boundary
point. If $p_j\to p$ in $\partial D$, choose $x_j\in D$ with
$|x_j-p_j|+|F(x_j)-q_{p_j}|<1/j$. Then $q_{p_j}\to q_p$,
so the extension is continuous.
Theorem~\ref{continuous} therefore gives \textup{(4)}.
By Section~\ref{distances}, \textup{(4)} implies \textup{(2)}
and \textup{(2)} implies \textup{(3)}. Finally, a finite set
admits constant normal fields on disjoint neighbourhoods of its
points, so Theorem~\ref{main} gives \textup{(3)}$\Rightarrow$\textup{(1)}.
\end{proof}

This proves the global implication from \textup{(5)} to
\textup{(2)}. In Section~\ref{half} we shall prove its local
version, where the pointwise estimate is assumed only at the
points of a single boundary fibre.

\section{Boundary fibres and points of finite type}\label{geometry}

We no longer assume that $F$ is continuous up to the boundary.

\subsection*{A disc through a boundary point}
We shall use the following observation on both sides of the
mapping. Let $a\in\partial\Omega$, where $\Omega=D$ or $G$.
Suppose there are arbitrarily small analytic discs $g$,
continuous on $\ol\D$, such that $g(0)=a$ and
$g(\partial\D)\subset\Omega$. Then every $f\in\oo(\Omega)$
extends holomorphically across $a$.

Indeed, take $a=0$ and choose a neighbourhood in which translation
in the direction $\nu_a$ increases signed distance at rate at
least $1/2$. Fix a small $\tau>0$ and then a disc so small that
$\tau\nu_a+g(\ol\D)\subset\Omega$. The function
\[
 b\longmapsto\frac1{2\pi}\int_0^{2\pi}
          f(b+g(e^{i\theta}))\,\dd\theta
\]
is holomorphic near the segment $[0,\tau\nu_a]$. Near its second
endpoint it equals $f(b)$. The identity theorem along the open
segment and connectedness of a small one-sided neighbourhood give
the assertion.

Such discs exist if the Levi form has a negative eigenvalue.
Indeed, for a defining function positive inside, restrict the
Taylor expansion to a complex tangential line with positive
Levi coefficient. Adding a quadratic holomorphic term in the
normal direction cancels the harmonic quadratic term. On the
resulting curve the defining function is
$c|\zeta|^2+O(|\zeta|^3)$ with $c>0$.

If the disc condition holds at $q\in\partial G$, apply the
observation to $\Pi_m(X)$. By \eqref{match} the tuple $X(y)$ has
a unique limit as $y\to q$, whose distinct entries form $L_q$.
In particular $\#L_q\le m$. If the condition holds at
$p\in L_q$, first extend $F$ across $p$. Its value there is $q$,
and the images of the small discs through $p$ give the required
discs through $q$. This proves the Levi form assertion in
Theorem~\ref{fibres}.

\subsection*{A finite-type estimate for groups of inverse images}
We recall \cite[Proposition 9.4]{S}. If $p\in\partial D$ has
finite type, there are a ball $B_0$ about $p$ and $C,\theta>0$
such that every holomorphic $h\colon\D\to D$ with $h(0)\in B_0$
satisfies
\begin{equation}\label{disc}
 |h'(0)|\le C\big(\sup_\D d\circ h\big)^\theta.
\end{equation}
Choose a smaller ball $B\Subset B_0$ about $p$ so that the
derivative of signed distance in the direction $\nu_p$ is at
least $3/4$ on a neighbourhood of $\ol B$.

\begin{lem}\label{tuples}
Let $Y(\zeta)$ be a holomorphic family of $j$ points in $D\cap B$
over $\D$, each at distance at most $e$ from $\partial D$,
$0<e<1$. Then
\[
 |(\Pi_j\circ Y)'(0)|\le C_j e^{\theta_j},\qquad \theta_j>0.
\]
Here holomorphy means that the coefficients of each locally
separated group, including the whole tuple, are holomorphic.
\end{lem}

\begin{proof}
For $j=1$ this is \eqref{disc}. Suppose the assertion holds for
smaller degrees with a common exponent $\gamma>0$. Put
$H=\Pi_j\circ Y$ and $l=|H'(0)|$. We may assume $l>0$.
By Cauchy's inequalities, $|H'|\ge l/2$ on $cl\D$ for a fixed
small $c>0$ with $cl<1/4$. Choose
$0<\alpha<\min(1,\gamma/j)$ and put $\tau=e^\alpha$.

If some tuple over $cl\D$ has diameter at least $\tau$, it
splits into two nonempty groups at distance at least $\tau/(2j)$.
To see this, join points less than $\tau/(2j)$ apart and take
one component of the resulting graph. By \eqref{match} and the
bound for $H'$ the groups remain separated over a disc of radius
$c'\tau^j$ about this parameter value. Apply the induction
hypothesis there after rescaling. The product rule for the
two polynomials gives $l\le Ce^\gamma\tau^{-j}$.

Otherwise let $a$ be the holomorphic mean of the entries. It
lies within $\tau$ of every entry on $cl\D$. Thus $a+2\tau\nu_p$
maps this disc into $D$, at distance at most $e+3\tau$ from
$\partial D$, for $e$ sufficiently small. Its centre lies in $B_0$.
By \eqref{disc}, $|a'(0)|\le C\tau^\theta/l$. The difference of
$H$ and the coefficient vector for $j$ copies of $a$ is $O(\tau)$
on $cl\D$. Cauchy's inequality gives $l^2\le C(\tau^\theta+\tau)$.
Both cases give the assertion.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{fibres}]
Every neighbourhood of $L_q$ contains $X(y)$ for $y$ sufficiently
close to $q$. If $L_q$ had more than $m$ components, it could be
partitioned into $m+1$ nonempty disjoint compact sets. Here we use
the equality of components and quasi-components in a compact
Hausdorff space. Take disjoint open neighbourhoods of the pieces.
For $y$ in a small connected one-sided neighbourhood of $q$, the
number of entries in each of these neighbourhoods is constant by
\eqref{move} and positive by the definition of $L_q$. This is
impossible.

Let $p\in L_q$ have finite type. Fix $r>0$ with $B(p,4r)\subset B$.
For $y$ near $q$ choose a radius in $[2r,3r]$ at distance at
least $r/(3m+3)$ from every $|x_i(y)-p|$. By \eqref{move} the
sphere about $p$ of this radius separates the inner group of
entries throughout $B(y,2c_r s)$, with $s=s(y)$ and $c_r>0$
fixed. Each entry has distance at most $Cs^{1/A}$ from $\partial D$
by \eqref{power}. If the inner group is nonempty, apply
Lemma~\ref{tuples} to the group on complex lines of radius
$c_rs$ about points of $B(y,c_rs)$. Integrating the resulting
coefficient estimates and using \eqref{match}, we get
\begin{equation}\label{step}
 d_{\rm sym}(X_{\rm in}(y),X_{\rm in}(y'))\le Cs^\lambda
 \quad (|y-y'|\le c_rs)
\end{equation}
with $0<\lambda<1$ independent of the radius chosen and of the
number of entries.

As in the proof of Lemma~\ref{loss}, join two points of
$G\cap B(q,h)$ by a chain of steps as in \eqref{step} with
$\sum_i s(y_i)^\lambda\le Ch^\lambda$. At each step choose
the sphere anew and follow an entry starting in $B(p,r)$.
The total displacement is at most $C'h^\lambda<r$. Hence every
point of $L_q\cap B(p,r)$ is approached by entries over every
sequence tending to $q$. A limiting $m$-tuple contains all these
points, so there are at most $m$ of them. Shrinking $r$ proves
that $p$ is isolated.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{geom}]
By Theorem~\ref{fibres}, each $L_q$ has two-dimensional Hausdorff
measure zero. All its coordinate projections have planar area
zero. On each projection $\bar z$ is a uniform limit of functions
holomorphic in neighbourhoods of the projection. Indeed, apply
the Cauchy--Pompeiu formula to a smooth function of compact
support equal to $\bar z$ near the projection and delete from
the integral an open neighbourhood of area $a$. The error is
$O(\sqrt a)$ uniformly, by splitting the kernel at radius
$\sqrt a$. The Stone--Weierstrass theorem now gives uniform
approximation of the components of $\nu$ on $L_q$ by functions
holomorphic in neighbourhoods of $L_q$. This gives \eqref{normal},
and Theorem~\ref{main} applies.
\end{proof}

\subsection*{A point of finite type in the target}
The following estimate is local in $q$ and valid in every
dimension.

\begin{lem}\label{firstexit}
Let $q\in\partial G$ be of finite type. For each $p\in L_q$
there are $C_p,\alpha_p>0$ such that \eqref{pointwise} holds.
\end{lem}

\begin{proof}
Apply \eqref{disc} in $G$ to the maps $\zeta\mapsto F(x+\zeta d(x)v/2)$,
$|v|=1$. By \eqref{power} their images have distance at most
$C d(x)^b$ from $\partial G$. Thus, for $F(x)$ near $q$,
\[
 |F'(x)|\le C d(x)^{-1+\beta}
\]
for any fixed $0<\beta<\min\{1,b\theta\}$. Choose $R>0$ so that
this estimate holds when $F(x)\in B(q,R)$. In a boundary chart
at $p$ join two points of $D\cap B(p,h)$ by two vertical segments
and a path at constant height $\Lambda h$ above the graph, with $\Lambda$
fixed sufficiently large. This last path has length $O(h)$.
Up to the first exit from $B(q,R)$, the length of the image
of the path is bounded by
\[
 C\left(\int_0^{\Lambda h} t^{\beta-1}\,\dd t+h^\beta\right)
 \le C'h^\beta .
\]
Choose $x_j\to p$ with $F(x_j)\to q$ and join $x_j$ to an
arbitrary $x\in D\cap B(p,h)$ in this way.
For $C'h^\beta<R/2$ and $j$ sufficiently large, $F(x_j)$ lies in
$B(q,R/2)$ and an exit is impossible. Letting $j\to\infty$ gives
$|F(x)-q|\le C'h^\beta$. Take $h=2|x-p|$ to obtain \eqref{pointwise}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
If $\partial D$ is of finite type, Theorem~\ref{fibres} shows
that each $L_q$ is a compact set of isolated points. It is
therefore finite, and Theorem~\ref{equiv} applies.

Suppose now that $\partial G$ is of finite type. Given any
$p\in\partial D$, take a cluster value $q$ of $F$ at $p$.
Such a value exists by boundedness and belongs to $\partial G$
by properness. Since $p\in L_q$, Lemma~\ref{firstexit} shows
that $F(x)\to q$ as $D\ni x\to p$. In particular the cluster
value is unique. This gives a continuous extension to $\ol D$,
and Theorem~\ref{continuous} gives smoothness.
\end{proof}

In either case $X$ is H\"older continuous of order $1/m$ on
$\ol G$ by Theorem~\ref{continuous}.

\section{Examples}\label{examples}

\subsection*{The exponent for the inverse images}
The exponent $1/m$ in Theorem~\ref{continuous} is sharp even
if both boundaries are real analytic and the mapping is polynomial.
For $m\ge2$ put
\[
 E_m=\{(z,w)\in\C\times\C^{n-1}: |z|^{2m}+|w|^2<1\},
 \qquad F_m(z,w)=(z^m,w).
\]
Then $F_m$ maps $E_m$ properly onto the unit ball with degree $m$.
Fix a unit vector $e\in\C^{n-1}$ and put
$y_t=(t,\sqrt{1-t^2}\,e)$ for $0\le t<1$. The tuple $X(y_0)$
consists of $m$ copies of $(0,e)$. For $t>0$ the first coordinates
of the entries of $X(y_t)$ are the $m$-th roots of $t$. Hence
\[
 d_{\rm sym}(X(y_t),X(y_0))\ge t^{1/m},\qquad
 |y_t-y_0|\le 2t .
\]
Thus no larger exponent is possible even for pairs of boundary
points.

\subsection*{A domain with both signs of the Levi form}
Theorem~\ref{main} can also be applied when $E^+(D)$ contains a
relatively open subset of $\partial D$. Take a smooth cutoff
$0\le\chi\le1$ on $[0,\infty)$
equal to one on $[0,1/4]$ and zero on $[1/2,\infty)$. Put
\[
 P(t)=-t\chi(t)+
 \begin{cases}
 0,&t\le1,\\
 (t-1)\exp(-1/(t-1)),&t>1 .
 \end{cases}
\]
For each positive integer $l$ consider the domain
\[
 D_l=\{(z,w)\in\C^2: |w|^2+P(|z|^{2l})<1\}.
\]
There is just one solution $t_0$ of $P(t)=1$,
and $P'(t_0)>0$. Each $D_l$ is a bounded domain, with disc fibres
over $|z|^{2l}<t_0$. Its boundary is smooth since either $w\ne0$
or $P'(|z|^{2l})>0$ and $z\ne0$. At $w=0$ the complex tangent
is the $w$-axis and the Levi form is positive there. For
$0<|z|^{2l}<1/4$ the defining function is
$|w|^2-|z|^{2l}-1$. The tangent vector with first coordinate one
has second coordinate $l|z|^{2l}/(z\bar w)$, so the Levi form
on it is $-l^2|z|^{2l-2}/|w|^2<0$. The part where
$1/2<|z|^{2l}<1$ and $|w|=1$ is foliated by complex curves.

Every proper holomorphic map of $D_l$ onto a bounded domain in
$\C^2$ with smooth boundary extends smoothly. Indeed, for any $q$
the points of $L_q$ with $w=0$ are isolated by
Theorem~\ref{fibres}, and form a compact, hence finite, set.
Use constant inward normals near these points. On the compact
remainder use $V=(0,-w)$. For $\rho(z,w)=|w|^2+P(|z|^{2l})-1$ we have
$V\rho=-|w|^2$, which gives \eqref{normal} with zero imaginary
part. The neighbourhoods of the two parts can be chosen disjoint.
The conclusion follows from Theorem~\ref{main}.

For $l>1$ an explicit branched example is
$(z,w)\mapsto(z^l,w)$ from $D_l$ to $D_1$. It is proper since
$D_l$ is the full inverse image of $D_1$ under this proper
polynomial map. Its critical set accumulates on $\{0\}\times\partial\D$.

\subsection*{An infinite boundary fibre on an unbounded domain}
On $\mathbb H\times\C$, where $\mathbb H=\{z\in\C:\re z>0\}$, the mapping
\[
 F(z,w)=(z,w+\exp(i\log z)),
\]
with $\log$ real on the positive axis, is an automorphism. For
$q=(0,0)$ one has
\[
 L_q=\{(0,w):e^{-\pi/2}\le |w|\le e^{\pi/2}\}.
\]
Indeed, for $z=r e^{i\theta}$ one has
$\exp(i\log z)=e^{-\theta}e^{i\log r}$. The modulus has precisely
the indicated range of limit values, and any limiting phase can
be obtained independently by a choice of $r\downarrow0$. Taking
$w=-\exp(i\log z)$ realises each point of the annulus. This
example has smooth boundary and degree one. Boundedness enters
the compactness argument for the inverse fibres and the global
estimates of Sections~\ref{distances}--\ref{upper}.

We do not know whether an infinite boundary fibre can occur for
a proper holomorphic mapping between bounded domains with
$C^\infty$ boundaries. By Theorem~\ref{equiv}, a positive answer
would also give a counterexample to continuous extension.

\section{Counting points by dilations}\label{dilation}

Fix $q\in\partial G$ and take local holomorphic coordinates
$(z,w)\in\C^{n-1}\times\C$ centred at $q$, with a defining
function $\rho$ \emph{positive} in $G$ and linear part $\re w$.
All statements about $F$ near $q$ in these coordinates include
the coordinate change. When writing $X(z,w)$ we take the fibre
over the corresponding point of $G$. Set
$\mathbb H=\{\lambda\in\C:\re\lambda>0\}$.

The following lemma is the reason for using a common sequence of
dilations. It allows the $m+1$ image points to approach the
boundary along different curves.

For positive numbers $b_i$ write
\[
 S_r(z,w)=(r^{b_1}z_1,\ldots,r^{b_{n-1}}z_{n-1},rw).
\]
We will consider a connected open set $\Omega\subset\C^n$ such
that $S_r(C)\subset G$ for every compact $C\subset\Omega$ and all
sufficiently small $r>0$ depending on $C$.

\begin{lem}\label{count}
Let $E$ be $L_q$ or one of its connected components. Suppose that
$p_1,\ldots,p_{m+1}\in E$ are distinct and that one of the following
conditions holds.
\begin{enumerate}
\item There is a complex linear form $\ell$ such that the
$a_i=\ell(p_i)$ are distinct and belong to $\partial(\ell(E))$ in $\C$.
\item $E$ contains no nonconstant analytic disc.
\end{enumerate}
Then there do not exist $r_j\downarrow0$ and $x_{ij}\to p_i$ in $D$
such that
\[
 S_{r_j}^{-1}F(x_{ij})\longrightarrow u_i\in\Omega
       \qquad(1\le i\le m+1).
\]
The points $u_i$ need not coincide. If $\#L_q>m$, points satisfying
the first condition with $E=L_q$ can always be chosen independently
of the dilations and of $\Omega$.
\end{lem}

\begin{proof}
For the last assertion choose $\ell$ separating any $m+1$ points
of $L_q$. The compact set $\ell(L_q)$ has at least $m+1$ boundary
points. Indeed, if it has interior, every ray from an interior point
meets its boundary. Otherwise the set is its own boundary. Choose
preimages of $m+1$ distinct boundary points.

Suppose, to the contrary, that such sequences exist. On each relatively compact
subdomain of $\Omega$ the coefficient vectors $\Pi_m(X(S_{r_j}u))$
are defined for all sufficiently large $j$ and uniformly bounded. By Montel's theorem and \eqref{match} a subsequence
converges locally uniformly to the coefficients of a continuous
family $Y(u)$ of $m$ points of $L_q$. Indeed, the tuples range
in the compact symmetric product of $\ol D$, and every limit
entry belongs to $L_q$ since $S_{r_j}u\to q$ locally uniformly.
Evaluating at the moving points $S_{r_j}^{-1}F(x_{ij})\to u_i$
shows that $p_i\in Y(u_i)$. Since $L_q$ has finitely many components by
Theorem~\ref{fibres}, $E$ is relatively open and closed in $L_q$.
The subtuple $Y_E(u)$ of entries in $E$ thus has constant length
$d\le m$ on $\Omega$, and $\Pi_d(Y_E(u))$ is holomorphic. Indeed
locally these coefficients are uniform limits of those of the
corresponding separated groups before passage to the limit.

In the first case put
\[
 A(T,u)=\prod_{x\in Y_E(u)}(T-\ell(x)).
\]
We have $A(a_i,u_i)=0$. If $A(a_i,\cdot)$ is not identically zero,
restrict it to a complex line on which the zero at $u_i$ is
isolated. Such a line is given by any direction where the first
nonzero homogeneous Taylor term does not vanish. On a small circle
about this zero, Rouch\'e's theorem shows that $A(T,\cdot)$ has a
zero inside the circle for every $T$ near $a_i$. This would make
$a_i$ an interior point of $\ell(E)$. Hence all $a_i$ are roots
of $A(\cdot,u)$ for every $u$, which is impossible.

In the second case take a point where the number of distinct
entries of $Y_E$ is maximal. Near that point each separated group
consists of copies of a single holomorphic function, its mean.
These functions are constant, as is seen by restriction to complex
lines. By the identity theorem $\Pi_d(Y_E)$ is constant on
$\Omega$, so the same tuple must contain all $m+1$ points.
\end{proof}

\subsection*{Choice of the radii}
In Lemma~\ref{count} the same sequence of dilations must work
at all the points $p_i$.
The following elementary observation will be useful. For each
$i$ let $R_i$ be a continuous function on $(0,t_0]$ satisfying
\[
 0<R_i(t)\le C_i t^{\beta_i},\qquad \beta_i>0 .
\]
For large $j$ let $v_{ij}$ be the first $v\ge\log(1/t_0)$ for
which $R_i(e^{-v})=2^{-j}$. Then
\[
 v_{i,j+1}>v_{ij},\qquad v_{ij}\le C'_i+j(\log 2)/\beta_i .
\]
The averages of $\sum_i(v_{i,j+1}-v_{ij})$ are bounded by
telescoping. The sums themselves are therefore bounded along
an infinite subsequence. Put $r_j=2^{-j}$ and $t_{ij}=e^{-v_{ij}}$.
Passing to a further subsequence gives, simultaneously for all $i$,
\begin{equation}\label{twolevels}
 R_i(t_{ij})=r_j,\quad R_i(t_{i,j+1})=r_j/2,\qquad
 t_{i,j+1}/t_{ij}\longrightarrow\lambda_i\in(0,1].
\end{equation}
Here $j+1$ refers to the original sequence.

In each application $F(x)\to q$ as $x\to p_i$ in $D$. Write
$\nu_i=\nu_{p_i}$ and
\[
 h_i(\zeta)=F(p_i+\zeta\nu_i).
\]
Since $d(p_i+t\lambda\nu_i)=t\re\lambda+O(t^2|\lambda|^2)$,
the mappings
\begin{equation}\label{scaledcurves}
 H_{ij}(\lambda)=S_{r_j}^{-1}h_i(t_{ij}\lambda)
\end{equation}
are defined on each compact subset of $\mathbb H$ for large $j$.
We take $R_i(t)=R(h_i(t))$, where $R$ is continuous and
$R(S_r u)=rR(u)$. Once local boundedness of \eqref{scaledcurves}
has been proved, let $H_i$ be limits along a common subsequence.
By \eqref{twolevels},
\[
 R(H_i(1))=1,\qquad R(H_i(\lambda_i))=1/2 .
\]
In particular $\lambda_i\ne1$ and $H_i$ is nonconstant.
If $H_i(\mu_i)\in\Omega$ for some $\mu_i\in\mathbb H$ for each
$i$, the points $x_{ij}=p_i+t_{ij}\mu_i\nu_i$ contradict
Lemma~\ref{count}.

\section{A pointwise estimate in arbitrary dimension}\label{half}

\begin{prop}\label{halfprop}
Suppose $|F(x)-q|=o(|x-p|^{1/2})$ as $D\ni x\to p$ for each
$p\in L_q$. Then $\#L_q\le m$.
\end{prop}

\begin{proof}
Suppose $\#L_q>m$ and choose $p_1,\ldots,p_{m+1}$ as in
Lemma~\ref{count}. We first show, for each $p=p_i$,
that the normal component satisfies
\begin{equation}\label{hopfray}
 \re w(F(p+t\nu_i))\ge c_p t\qquad(0<t\ll1).
\end{equation}
Choose a small $a>0$ so that the closed disc
$p+a(1-\zeta)\nu_i$ lies in $D$ except for its point of tangency
at $\zeta=1$. Write $f(\zeta)$ for its image under $F$, with
$f(1)=0$ in our coordinates. We have
$|f(\zeta)|=o(|1-\zeta|^{1/2})$. Since $\rho=\re w+O(|(z,w)|^2)$
and $\rho(f)>0$ away from $1$, failure of \eqref{hopfray} gives a
sequence $\tau\downarrow0$ with
$\re w(f(1-\tau))=o(\tau)$.

We shall construct a disc through the origin whose boundary
lies in $G$. A translation by $-f(1-\tau)$
produces a quadratic error of order $o(\tau)$ and a mixed
error of order $o(\sqrt{\tau|1-\zeta|})$. To compensate for
the latter we add a square root term in the normal direction.
Put $e_n=(0,1)$ in the splitting $(z,w)$ and set
$\phi(\zeta)=1-\zeta+(1-\zeta)^{3/2}$, taking powers real on the
positive axis. On the unit circle near $1$, writing $u=|1-\zeta|$,
we have $\re\phi(\zeta)\le-c u^{3/2}$. Consider the discs
\begin{align*}
 g_\tau(\zeta)={}&f(\zeta)-f(1-\tau)
  +b\big(\phi(1-\tau)-\phi(\zeta)\big)e_n\\
 &+\tfrac b4\sqrt{\tau}\big((1-\zeta)^{1/2}-\sqrt{\tau}\big)e_n .
\end{align*}
They take the value zero at $1-\tau$. We claim that their
boundaries are in $G$ for small fixed $b>0$ and sufficiently
small $\tau$ in the sequence.

Indeed $\re (1-\zeta)^{1/2}\ge\sqrt{u/2}$ on the circle. Hence
the real normal part of $g_\tau-f$ is at least
$c_0 b(\tau+u^{3/2}+\sqrt{\tau u})-o(\tau)$ near $1$. Write
$|f(1-\tau)|\le e(\tau)\sqrt{\tau}$ with $e(\tau)\to0$. The error
on replacing $\rho(g_\tau)-\rho(f)$ by this real normal part is
bounded by
\[
 C\big(|f(\zeta)|+|g_\tau-f|\big)|g_\tau-f|,\qquad
 |g_\tau-f|\le e(\tau)\sqrt{\tau}+Cb(u+\tau).
\]
For the quadratic error use
$|g_\tau-f|^2\le2e(\tau)^2\tau+C b^2(u^2+\tau^2)$.
Furthermore $|f(\zeta)|bu=o(bu^{3/2})$, and
$|f(\zeta)|e(\tau)\sqrt{\tau}\le C e(\tau)\sqrt{\tau u}$.
First choose the arc so small that the terms involving $b^2u^2$,
$b|f(\zeta)|u$ and $b|f(\zeta)|\tau$, including their fixed
constants, are together at most $\tfrac14 c_0b(u^{3/2}+\tau)$
for $0<b\le1$. Fix $b$ sufficiently small on the compact
complement of the arc, where $f$ takes values in $G$. Then
take $\tau$ sufficiently small along the chosen sequence.
The mixed term satisfies
\[
 C e(\tau)\sqrt{\tau u}\le \tfrac14 c_0 b\sqrt{\tau u}.
\]
The remaining terms, of orders $o(\tau)$, $O(e(\tau)^2\tau)$
and $O(b^2\tau^2)$, are together at most $\tfrac14 c_0b\tau$.
Thus $\rho(g_\tau)>0$ on the small arc, and the rest of the
circle is mapped into $G$ by the choice of $b$.

Precompose by a disc automorphism taking
zero to $1-\tau$. By taking $a$ and then $b$ arbitrarily small
we contradict the disc observation of Section~\ref{geometry}.
This proves \eqref{hopfray}.

Apply \eqref{twolevels} to $R_i(t)=|w(h_i(t))|$ with $b_l=1/2$
in all tangential coordinates. For the limiting domain take
$\Omega=\{\re W+P_2(Z)>0\}$, where $P_2$ is the tangential quadratic
part of $\rho$. The required compact inclusion follows from
$r^{-1}\rho(\sqrt r Z,rW)\to\re W+P_2(Z)$, and $\Omega$ is
connected. By \eqref{hopfray}, $t_{ij}\le C r_j$, so the
tangential components of \eqref{scaledcurves} tend to zero uniformly
on compact subsets of $\mathbb H$. On each such compact set the
real part of the scaled normal component is bounded below by
$-o(1)$, since $|h_i(t_{ij}\lambda)|^2=o(t_{ij})$.
At $\lambda=1$ the normal component has modulus one. Thus it is
locally bounded by the half-plane Schwarz lemma, applied after
adding $1$ on relatively compact connected subdomains containing
$1$ and using a finite chain of discs. The limits have the form
$(0,W_i)$, with $\re W_i\ge0$. By \eqref{twolevels}, $W_i$ is
nonconstant, so $\re W_i>0$. Lemma~\ref{count} gives the required
contradiction.
\end{proof}

\section{Finite type in the target}\label{target}

We first treat a class of points in arbitrary dimension. Let
$k_i\ge2$ be integers and put
\[
 R(z,w)=|w|+\sum_{i=1}^{n-1}|z_i|^{k_i},
 \qquad S_r(z,w)=(r^{1/k_1}z_1,\ldots,r^{1/k_{n-1}}z_{n-1},rw).
\]
Suppose in the coordinates at $q$ we have
\begin{equation}\label{normalform}
 \rho(z,w)=\rho_0(z,w)+O(R(z,w)^{1+\epsilon}),\qquad
 \rho_0(z,w)=\re w+P(z),\quad \epsilon>0,
\end{equation}
where $P$ is a real polynomial in $z,\bar z$ with
$P(r^{1/k_1}z_1,\ldots,r^{1/k_{n-1}}z_{n-1})=rP(z)$.
We assume that the hypersurface $\{\rho_0=0\}$ is of finite
D'Angelo type at every point. We impose no sign condition on $P$.

\begin{prop}\label{modelprop}
At any point $q$ satisfying these hypotheses, $\#L_q\le m$.
\end{prop}

We record first why $q$ itself has finite type. For a curve germ
$(z(\zeta),w(\zeta))$ at $0$, put
$d_0=\min\{\operatorname{ord}w,\min_{1\le i<n} k_i\operatorname{ord}z_i\}$,
where a zero component has order infinity. In each component
retain the leading monomial only if it realises this minimum,
putting all other components equal to zero. The resulting
nonconstant curve does not lie in $\{\rho_0=0\}$. By homogeneity
the term of degree $d_0$ in $\rho$ on the original curve is
precisely $\rho_0$ on this monomial curve, and is nonzero.
Thus the type at $q$ is at most $\max k_i$.

\subsection*{An estimate for discs near the model hypersurface}
We need the following estimate for the polynomial $\rho_0$.
There are $C,\theta>0$ such that
\begin{equation}\label{modelthin}
 |H'(0)|\le C\big(\sup_\D|\rho_0\circ H|\big)^\theta
\end{equation}
for holomorphic $H\colon\D\to\C^n$ satisfying $R(H)\le1$.
This follows directly from \eqref{disc}. Indeed, the change of
real coordinates $(Z,W)\mapsto(Z,W+P(Z))$ is a smooth
diffeomorphism taking $\{\rho_0>0\}$ onto a half-space.
We may therefore choose a bounded smooth domain agreeing with
$\{\rho_0>0\}$ on a neighbourhood of $\{R\le2\}$, by rounding off
a sufficiently large half-ball away from this compact set in the
new coordinates. The estimate \eqref{disc} holds uniformly for
centres near the compact part of its boundary given by
$\rho_0=0$, $R\le 3/2$, by a finite covering. If
$e=\sup_\D|\rho_0\circ H|$ is small and positive, apply that
estimate to $H+(0,2e)$. The translated disc lies inside the
domain at distance at most $3e$ from the boundary and its
derivative is unchanged. For $e=0$ the disc is constant by
finite type, and for $e$ bounded away from zero Cauchy's
inequality suffices.

\subsection*{An estimate for discs near the origin}
Suppose $\#L_q>m$. For every holomorphic polynomial disc $Z$ in
$\C^{n-1}$ with $Z(0)=0$ we have
\begin{equation}\label{jensen}
 \int_{\partial\D}P(Z)\,\dd\sigma\le0,
\end{equation}
where $\sigma$ is normalised arc length. In fact, if the mean
$\mu$ were positive, take a holomorphic polynomial $W$ with
$W(0)=0$ and real part $\mu-P(Z)$ on the circle. The discs
$S_r(Z,W)$ would be centred at the origin and have boundary
strictly in $G$ for small $r$, contrary to Section~\ref{geometry}.
By approximation, \eqref{jensen} also holds for discs holomorphic
near $\ol\D$. The sign in this inequality corresponds to
$\rho>0$ inside $G$.

\begin{lem}\label{harnack}
Suppose the model in \eqref{normalform} has finite type
everywhere and satisfies \eqref{jensen}. If $h\colon\D\to G$
is holomorphic with image in a sufficiently small neighbourhood
of $q$, then
\[
 \sup_{|\zeta|\le1/2} R(h(\zeta))\le C R(h(0)).
\]
\end{lem}

\begin{proof}
Put $M(v)=\max_{|\zeta|\le v}R(h(\zeta))$ and $R_*=R(h(0))$.
Consider $1/2\le u<v\le3/4$, write $\delta=v-u$, $M=M(v)$,
and normalise $H=(Z,W)=S_M^{-1}h$. Then $R(H)\le1$ on $v\ol\D$.
With $\kappa=\min_i 1/k_i$ put
\[
 E=(R_*/M)^\kappa+M^\epsilon .
\]
On every circle of radius at most $v$ apply \eqref{jensen} to
$Z-Z(0)$ after rescaling the parameter. Since $|Z(0)|\le
C(R_*/M)^\kappa$ and $|W(0)|\le R_*/M$, the nonnegative function
$M^{-1}\rho(h)$ has mean at most $CE$ on each such circle.
It differs from $\rho_0(H)$ by at most $CM^\epsilon$.
Consequently the mean of $|\rho_0(H)|$ is at most $CE$.

On circles of radius at most $u+\delta/2$, the angular derivative
of $\rho_0(H)$ is bounded by $C/\delta$ by Cauchy's estimate.
A maximum of absolute value $b$ therefore persists with value
at least $b/2$ on an arc of normalised length at least $c b\delta$,
decreasing $c$ if necessary since $b$ is bounded. Hence
\[
 \sup_{|\zeta|\le u+\delta/2}|\rho_0(H(\zeta))|
 \le C(E/\delta)^{1/2}.
\]
Applying \eqref{modelthin} on discs of radius $\delta/2$ gives
\[
 \sup_{|\zeta|\le u}|H'(\zeta)|
 \le C\delta^{-1}(E/\delta)^{\theta/2}.
\]
If $M(u)\ge M/2$ and $R_*\le M/4$, then $R(H)$ varies by at
least $1/4$ between zero and some point in $u\ol\D$. Since $R$
is Lipschitz on the bounded normalised set, integration gives
\begin{equation}\label{width}
 v-u\le C\big((R_*/M)^\gamma+M^\gamma\big)
\end{equation}
with $\gamma=\min(\kappa,\epsilon)\theta/(2+\theta)$.

If $M(1/2)>4R_*$, subdivide $[1/2,3/4]$ at the first radii
where $M$ reaches $2^jM(1/2)$, $j=1,2,\ldots$, retaining also
the last, possibly shorter, interval. Apply \eqref{width} to each interval.
The terms $(R_*/M)^\gamma$ are summable starting at the left
endpoint, and the terms $M^\gamma$ starting at the right. Thus
\[
 \tfrac14\le C\big((R_*/M(1/2))^\gamma+M(3/4)^\gamma\big).
\]
Choose the initial neighbourhood so small that the last term,
including its constant, is at most $1/8$. The conclusion follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{modelprop}]
Suppose $\#L_q>m$ and choose the $p_i$ of Lemma~\ref{count}.
Use \eqref{twolevels} with $R_i(t)=R(h_i(t))$, which has a power
upper bound by Lemma~\ref{firstexit}. On each compact subset of
$\mathbb H$, $h_i(t_{ij}\lambda)\to0$ uniformly. Apply
Lemma~\ref{harnack} along finitely many overlapping discs in
$\mathbb H$ starting at $1$, with the next centre in the concentric
half-disc. It follows that $R(h_i(t_{ij}\lambda))\le C r_j$
on each compact set. Thus \eqref{scaledcurves} has locally
uniform subsequential limits $H_i$ in $\{\rho_0\ge0\}$, and
\eqref{twolevels} shows that all are nonconstant. None can lie
entirely in the finite-type hypersurface $\{\rho_0=0\}$.
The open set $\Omega=\{\rho_0>0\}$ is connected, since it is a
graph domain in $\re W$, and its compact sets have the required
inclusion by \eqref{normalform}. Each $H_i$ meets $\Omega$,
contradicting Lemma~\ref{count}.
\end{proof}

\section{Boundary fibres in dimension two}\label{flat}

We first treat the second case of Theorem~\ref{dimtwo}. The
following proposition applies in any dimension when the indicated
normal form is available.

\begin{prop}\label{highorder}
Suppose \eqref{pointwise} holds for each $p\in L_q$, and for
arbitrarily large integers $N$ there are local holomorphic
coordinates at $q$ such that
\begin{equation}\label{flatmodel}
 \rho(z,w)=\re w+O(|z|^{N+1}+|w|\,|(z,w)|).
\end{equation}
Then $\#L_q\le m$.

\end{prop}
\begin{proof}
Suppose otherwise and fix the $m+1$ points of
Lemma~\ref{count}. Take $N$ so large that $N\alpha_{p_i}>A$
for each $i$, with $A$ as in \eqref{power}. Write $h_i=(z_i,w_i)$
in these coordinates. For $\lambda$ in compact subsets of
$\mathbb H$ we have, uniformly as $t\downarrow0$,
\[
 \rho(h_i(t\lambda))\ge c t^A,\qquad
 |h_i(t\lambda)|\le C t^{\alpha_{p_i}} .
\]
The first estimate uses comparability of the defining function
and the distance. Thus $|z_i|^N=o(\rho(h_i))$, and
\eqref{flatmodel} implies
\[
 |w_i|\ge c'\rho(h_i),\qquad \re w_i\ge-o(1)|w_i|.
\]
Apply \eqref{twolevels} to $R_i(t)=|w_i(t)|$. On any relatively
compact connected subdomain of $\mathbb H$ containing $1$, the
values of $w_i(t_{ij}\lambda)$ belong to the sector
$|\arg w|<3\pi/4$ for large $j$. The real part of its principal
square root is positive harmonic and comparable to the modulus
of that square root. Harnack's inequality gives
$|w_i(t_{ij}\lambda)|\le C r_j$ locally uniformly. Also
$|z_i(t_{ij}\lambda)|^N=o(r_j)$ there. With
$S_r(Z,W)=(r^{1/N}Z,rW)$ the scaled curves therefore have limits
$(0,W_i)$, $\re W_i\ge0$. The two levels make $W_i$ nonconstant,
so $\re W_i>0$. By \eqref{flatmodel} we may take
$\Omega=\{\re W>0\}$ in Lemma~\ref{count}, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dimtwo}]
In $\C^2$ there is just one tangential coordinate $z$. In the Taylor
expansion of $\rho(z,0)$ remove the harmonic terms one degree at
a time by adding a holomorphic monomial in $z$ to the normal
coordinate. At a given degree this changes only its harmonic part
and terms of higher degree, since the linear term is $\re w$.
If after removal the first nonzero mixed term occurs in degree $k$,
we obtain
\[
 \rho=\re w+P_k(z,\bar z)+O(|z|^{k+1}+|w|\,|(z,w)|)
\]
with $P_k$ homogeneous and nonharmonic. This gives
\eqref{normalform} with weight $1/k$ and $\epsilon=1/k$.
The model is of finite type everywhere. In fact at any base point
the Taylor expansion of $P_k$ has a nonzero mixed term of degree
at most $k$. If the tangential component of a curve varies to
order $l$, the mixed terms of lowest degree $j$ in this expansion
give nonzero mixed terms of degree $jl$ on the curve, which
$\re W$ cannot cancel. If the normal component varies to order
less than $l$, its linear contribution already gives the order
of contact. A purely normal curve is immediate. Thus the type is
at most $k$. Proposition~\ref{modelprop} applies.

If the procedure never encounters a mixed term it gives
\eqref{flatmodel} to any prescribed finite order, and the curves
$w=0$ in the successive coordinates exhibit infinite type.
Conversely the preceding finite-type case excludes infinite type.
The second assertion now follows from Proposition~\ref{highorder}.
If $\partial G$ is of finite type, all $L_q$ are therefore finite.
Theorem~\ref{equiv} gives the last assertion.
\end{proof}

\subsection*{Infinite boundary fibres}
In any dimension, a finite $L_q$ has at most $m$ points by
Theorem~\ref{fibres}. An infinite $L_q$ contains a nonsingleton
compact connected component in $E^+(D)$. In particular no $L_q$
is countably infinite. The preceding proofs also give a lower
bound for the size of the exceptional set in each such component.

\begin{prop}\label{bad}
Let $L_q$ be infinite. For $n=2$ let $B_q$ consist of the points
$p\in L_q$ where \eqref{pointwise} fails for every positive exponent.
For $n>2$ let $B_q$ consist of the points $p\in L_q$ where
$|F(x)-q|=o(|x-p|^{1/2})$ fails. For each connected component
$K$ of $L_q$ one has
\[
 \HH^1(B_q\cap K)\ge\diam K.
\]
If $K$ contains no nonconstant analytic disc, then
$\#(K\setminus B_q)\le m$. If $L_q$ itself contains no such
disc, then $\#(L_q\setminus B_q)\le m$.
\end{prop}

\begin{proof}
Let $E=K$ or $E=L_q$. For any complex linear form $\ell$,
\[
 \#\big(\ell(E\setminus B_q)\cap\partial(\ell(E))\big)\le m .
\]
Indeed, otherwise choose $m+1$ points in $E\setminus B_q$
above distinct such values. In dimension two $q$ is necessarily
of infinite type by Theorem~\ref{dimtwo}. The proof using
\eqref{flatmodel} needs the estimates only at the chosen points.
In higher dimensions the same observation applies to the proof
of Proposition~\ref{halfprop}. In each case we obtain a common
sequence forbidden by Lemma~\ref{count}. When $E$ contains no
nonconstant analytic disc, the second part of the lemma applies
to any $m+1$ points of $E\setminus B_q$, proving the last assertions.

For a nonsingleton $K$ take a complex linear form of norm one
whose real part realises the diameter on a pair of points of $K$.
Then $I=\re\ell(K)$ is an interval of length $\diam K$. For every
$t\in I$ the point with largest imaginary part in
$\ell(K)\cap(t+i\R)$ belongs to $\partial(\ell(K))$. Except for
at most $m$ values of $t$, all its preimages in $K$ belong to
$B_q$. The estimate follows since $\re\ell$ is $1$-Lipschitz.
\end{proof}

By Theorems~\ref{equiv} and \ref{continuous}, a failure of continuous extension is equivalent
to the existence of an infinite inverse cluster set. In that case
there must even be some $q'\in\partial G$ for which a component
of $L_{q'}$ has positive $\HH^2$ measure. Otherwise the approximation
argument in the proof of Corollary~\ref{geom} applies to every
$L_{q'}$. The argument does not give this assertion for a
prescribed infinite fibre.


\begin{thebibliography}{99}

\bibitem{BC} S. R. Bell and D. Catlin,
\emph{Boundary regularity of proper holomorphic mappings},
Duke Math. J. \textbf{49} (1982), 385--396.

\bibitem{Ca} D. Catlin,
\emph{Subelliptic estimates for the $\overline\partial$-Neumann
problem on pseudoconvex domains},
Ann. of Math. (2) \textbf{126} (1987), 131--191.

\bibitem{DF} K. Diederich and J. E. Forn\ae ss,
\emph{Boundary regularity of proper holomorphic mappings},
Invent. Math. \textbf{67} (1982), 363--384.

\bibitem{DP} K. Diederich and S. Pinchuk,
\emph{Proper holomorphic maps in dimension $2$ extend},
Indiana Univ. Math. J. \textbf{44} (1995), 1089--1126.

\bibitem{E} A. Edigarian,
\emph{On the extension of proper holomorphic mappings between
domains with real-analytic boundaries},
\href{https://arxiv.org/abs/2612.38749v1}{arXiv:2612.38749v1} (2026).

\bibitem{EP} A. Edigarian,
\emph{Boundary extension of proper holomorphic mappings},
\href{https://hexagonmath.org/2612.11222v1}{Hexagon 2612.11222v1} (2026).

\bibitem{F} F. Forstneri\v c,
\emph{Proper holomorphic mappings: a survey},
in \emph{Several Complex Variables}, Math. Notes \textbf{38},
Princeton Univ. Press, Princeton, NJ, 1993, 297--363.

\bibitem{Li} X. Li,
\emph{Smooth boundary extension of biholomorphisms and continuous
proper holomorphic maps},
\href{https://hexagonmath.org/2612.06479v1}{Hexagon 2612.06479v1} (2026).

\bibitem{MM} C. A. Micchelli and P. Milman,
\emph{A formula for Kergin interpolation in $\R^k$},
J. Approx. Theory \textbf{29} (1980), 294--296.

\bibitem{S} A. D. Sarkar,
\emph{One-sided boundary extension of biholomorphisms},
\href{https://hexagonmath.org/2612.10997v1}{Hexagon 2612.10997v1} (2026).

\end{thebibliography}
\end{document}